\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=30mm,top=29mm,bottom=30mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,
urlcolor=MidnightBlue,pdftitle={Moments of shifted Prime-divisor Function}}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\EE}{\mathbb E}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Moments of shifted Prime-divisor Function]{Moments of the shifted prime-divisor functions over Shifted Primes}
\author{Yuchen Fan}
\address{Courant Institute of Mathematical Sciences, New York University,
New York, USA}
\email{yf2085@cims.nyu.edu}
\date{}
\begin{document}
\begin{abstract}
Let $\omega_a^*(n)$ count the positive divisors $d$ of $n$ for which
$d+a$ is prime. We study the positive real moments of $\omega_a^*(r-b)$
as $r$ runs over the primes. For fixed nonzero shifts with $a$ even or
$b$ odd, the moments of order $0<s<1$ converge to finite positive
limits. At $s=1$ the mean grows as a constant times $\log\log X$.
For $s>1$, using Theorem~12 of Hughes on primes with a prescribed
family of factors in a shift, we obtain an asymptotic with main term
$C_s(a,b)(\log X)^{2^s-s-1}$. We express $C_s(a,b)$ as the product
of local densities and a moment of a random partition. At integral
orders the latter factor reduces to an integral over a simplex.
The proof for real orders uses a mean-square comparison after weighting
the integers by $\tau(n)^s$. For integral orders we also show
precisely when a coprimality condition is needed in the corresponding
sum of reciprocal totients.
\end{abstract}
\maketitle

\section{Introduction}

For a nonzero integer $a$, let
\[
 \omega_a^*(n)=\sum_{\substack{d\mid n\\d+a\in\PP}}1
 \qquad(n\ge1),
\]
where $\PP$ denotes the set of positive primes and divisors are
positive. We are concerned with the moments
\[
 M_s(X;a,b)=\frac{1}{\pi(X)}
       \sum_{\substack{b<r\le X\\r\in\PP}}\omega_a^*(r-b)^s
       \qquad(s>0).
\]
Throughout the paper $a,b$ are fixed nonzero integers. We assume that
$a$ is even or $b$ is odd. Indeed, if $a$ is odd and $b$ is even, then
for odd $r$ the only possible divisor is $d=2-a$, provided it is positive.

The function $\omega_1^*$ on the natural numbers was studied, among
others, by Fan and Pomerance \cite{FP}. Gabdullin \cite{Gab} obtained
the order of magnitude of all its integral moments of order at least
two, namely
\[
       \frac1X\sum_{n\le X}\omega_1^*(n)^k
                  \asymp_k(\log X)^{2^k-k-1}\qquad(k\ge2).
\]
Here $k$ is an integer. Over shifted primes, Fan \cite[Theorems~2.2 and~2.4]{Fan}
evaluated the first moment and showed that $M_2(X;a,b)\asymp\log X$.
After Theorem~2.4, Fan \cite[p.~24]{Fan} conjectured a leading asymptotic
of order $(\log X)^{2^k-k-1}$ for the $k$th moment, $k\ge2$. Our
object is to determine the leading term for every fixed real order.
The power $2^s-s-1$ is negative for $0<s<1$. In that range
a fixed divisor already gives a positive contribution to the
limiting moment, and a different main term is needed.

We give the constants first. Let $U$ be a uniformly distributed
element of the profinite group $\widehat{\mathbb Z}^{\,\times}$.
Equivalently, its residues are compatible under reduction and its
residue modulo each positive integer $m$ is uniform on the reduced
residue classes. Put
\begin{equation}\label{eq:W}
 W_{a,b}=\one_{a=b}+
     \sum_{\substack{d\ge1\\d+a\in\PP}}\one_{U\equiv b\pmod d}.
\end{equation}
The term outside the sum accounts for the moving divisor $r-b$ itself.

For $s>0$, write $Q=2^s$ and
$\rho_c(p)=1-\one_{p\nmid c}/(p-1)$. For $s\ge1$ define
\begin{equation}\label{eq:singular}
 \mathfrak S_s(a,b)=\prod_p
 \left(1-\frac1p\right)^{Q-s-1}
 \left\{\rho_b(p)\rho_a(p)^s
    +\one_{p\nmid b}\sum_{e\ge1}
       \frac{(\rho_a(p)+e\one_{p\nmid a})^s}{p^e}\right\}.
\end{equation}
Here and below a product indexed by $p$ runs over the primes.
For $p\nmid ab$ the expression in braces is
$1+(Q-s-1)/p+O_s(p^{-2})$. Thus the product converges absolutely.
Every factor is positive, as is seen at $p=2$ by the parity assumption.

For $s>1$ let $U_1,U_2,\ldots$ be independent random variables with
density $Q(1-u)^{Q-1}$ on $(0,1)$. Set
\[
 P_j=U_j\prod_{i<j}(1-U_i),\qquad
 Z=\sum_{j\ge1}B_jP_j,
\]
where the $B_j$ are independent fair Bernoulli variables, independent
of $P=(P_j)_{j\ge1}$. The order of the two expectations in
\begin{equation}\label{eq:I}
 \mathfrak I_s=\frac{1}{\Gamma(Q)}
    \EE\left[\left(\EE[Z^{-1}\mid P]\right)^s\right]
\end{equation}
is important. The inner expectation averages over the choice of a
divisor of a given integer. The outer one averages over the integers.
The same partition $P$ is retained when several divisors are chosen.

\begin{theorem}\label{thm:main}
Let $a,b\ne0$ be fixed integers, with $2\mid a$ or $2\nmid b$.
The variable $W_{a,b}$ is finite almost surely. For every fixed real
$s>0$, as $X\to\infty$,
\begin{equation}\label{eq:main}
 M_s(X;a,b)\sim
 \begin{cases}
   \EE[W_{a,b}^{\,s}],&0<s<1,\\
   \mathfrak S_1(a,b)\log\log X,&s=1,\\
   \mathfrak I_s\mathfrak S_s(a,b)(\log X)^{2^s-s-1},&s>1 .
 \end{cases}
\end{equation}
All the constants in \eqref{eq:main} are finite and strictly positive.
\end{theorem}

The assertion for $s=1$ is Fan's theorem. The argument for $s>1$
uses the prime comparison in Hughes \cite[Theorem~12]{Hughes}.
We state the precise input in Section~\ref{sec:transfer}. This is a
recent preprint and the result for $s>1$ depends on that theorem.
The argument for $0<s<1$ is independent of it.

For an integer $k\ge2$ the factor in \eqref{eq:I} has the form
\begin{equation}\label{eq:integerI}
 \mathfrak I_k=
 \int_{\substack{t_S\ge0\ (S\ne\varnothing)\\
                  \sum_{S\ne\varnothing}t_S\le1}}
       \prod_{i=1}^k\frac{1}{\sum_{S\ni i}t_S}
       \prod_{S\ne\varnothing}dt_S ,
\end{equation}
where $S$ ranges over subsets of $\{1,\ldots,k\}$.
In particular $\mathfrak I_2=\zeta(2)$, and the second-moment
constant is
\begin{equation}\label{eq:C2}
 \frac{\pi^2}{6}
 \prod_{p\nmid ab}\left(1+\frac4{p(p-1)}\right)
 \prod_{p\mid a}\left(1-\frac1p\right)
 \prod_{\substack{p\mid b\\p\nmid a}}\frac{(p-2)^2}{p(p-1)} .
\end{equation}
We verify these evaluations in Section~\ref{sec:constants}. In particular the
main term can depend on $b$. If two divisors $p-a,q-a$ of $r-b$
are specified, the progression for $r$ has modulus
$[p-a,q-a]$, their least common multiple. Its residue $b$ must be
coprime to this modulus unless $r\mid b$. This qualification is
relevant to the intermediate comparison with a sum of reciprocal
totients in the display preceding Fan's general moment conjecture.
We also obtain the following comparison, in which
$[d_1,\ldots,d_k]$ denotes the least common multiple.

\begin{theorem}\label{thm:lcm}
Under the hypotheses of Theorem~\ref{thm:main}, let $k\ge2$ be an
integer. Then
\begin{equation}\label{eq:lcm}
 \sum_{\substack{[d_1,\ldots,d_k]\le X\\
           ([d_1,\ldots,d_k],b)=1\\d_i+a\in\PP\ (1\le i\le k)}}
          \frac1{\varphi([d_1,\ldots,d_k])}
       \sim M_k(X;a,b).
\end{equation}
The sum is over ordered tuples of positive integers, with repetitions
allowed. The coprimality condition can be omitted without changing
the leading term if and only if every prime factor of $b$ divides $a$.
\end{theorem}

\subsection*{Plan of the proof}
For a real order $s>1$ we use the identity
\[
 \omega_a^*(n)^s=\frac{\tau(n)^s}{(\log X)^s}
       \left(\frac{\log X}{\tau(n)}\omega_a^*(n)\right)^s
       \qquad (X<n\le2X).
\]
Here $\tau(n)$ denotes the number of divisors of $n$. We shall
weight the shifted primes by $\tau(n)^s$ and approximate the quantity
in parentheses in mean square, first keeping only divisors larger
than $X^\varepsilon$. This requires at most two primality conditions
on divisors in addition to the primality of $n+b$. The distribution
of an average over ordinary divisors can then be computed by taking
arbitrarily many independent samples from the divisors of $n$.
Upper bounds for integral moments with an auxiliary weight justify
both the removal of the cutoff and passage to the real moment.
In the range $0<s<1$ the same bounds show that the contribution of
large proper divisors is negligible. For Theorem~\ref{thm:lcm}
we retain the local density for $n+b$ in the divisor sum and use
partial summation followed by a Tauberian argument.

\subsection*{Notation}
We write $L=\log X$, $\omega(n)=\sum_{p\mid n}1$ and
$\vartheta(m)=\one_{m\in\PP}\log m$ for $m\ge2$, with
$\vartheta(m)=0$ otherwise. The symbol $v_p(n)$ denotes the exponent
of $p$ in $n$. We write $P^-(n)$ for the least prime factor of $n$, with
$P^-(1)=\infty$, and $\Lambda$ for the von Mangoldt function.
Implied constants may depend on the fixed shifts,
moment orders and the fixed numbers of variables occurring in the argument.

\section{A weighted upper bound sieve}\label{sec:sieve}

For \(C\geq 0\) and \(n\geq 1\), write
\[
 R_C(n)=\prod_{p\mid n}\left(1+\frac Cp\right).
\]
We denote by \(n_W\) the largest divisor of \(n\) all of whose prime
factors are at most \(W\), with \(n_\infty=n\). We shall need an
estimate uniform both in \(W\) and in the integer already present in
the argument of the divisor function.

\begin{lemma}\label{lem:one}
Let \(m\geq 0\) be an integer, \(\rho\in\mathbb R\), \(C\geq 0\), and
\(H\geq 1\). Suppose that \(A_i,c_i\) are integers with \(A_i\geq 1\)
and \(1\leq |c_i|\leq H\), and that
\[
 \Delta=\prod_{i=1}^m A_i c_i
         \prod_{1\leq i<j\leq m}(A_i c_j-A_j c_i)\ne 0.
\]
An empty product is understood to be one. Let \(V\geq 1\),
\(2\leq W\leq\infty\), \(M\) be a positive integer, and \(D\leq V^{1/8}\)
be a positive squarefree integer. There is a constant \(C_1\geq 1\),
depending only on \(m,\rho,C,H\), such that for every integer \(u\),
\begin{align*}
 &\sum_{\substack{V\leq v<2V,\ v\equiv u\pmod D\\
                  A_i v+c_i\in\PP\ (1\leq i\leq m)}}
 R_C(v)\left(\frac{\tau((Mv)_W)}{\tau(M_W)}\right)^\rho\\
 &\hspace{15mm}\ll_{m,\rho,C,H}
 \frac{V C_1^{\omega(D)}}{D(\log(2V))^m}
 \bigl(\log(2\min(V,W))\bigr)^{2^\rho-1}
 R_{C_1}(M|\Delta|).
\end{align*}
In particular, no coprimality condition on \(u,D\) is needed.
\end{lemma}

\begin{proof}
Put \(z=2^\rho\), \(h=m+1\) and, locally in this proof,
\(L=\log(2V)\). Constants in the
proof may depend on the four parameters in the statement. We may take
\(V\) sufficiently large, since
\(1\leq \tau((Mv)_W)/\tau(M_W)\leq\tau(v)\).

\smallskip
\noindent\textit{The prime powers.}
Define
\[
 z_p=
 \begin{cases}
 z,&p\leq W\ \text{and either }\rho\geq0\ \text{or }p\nmid M,\\
 1,&\text{otherwise}.
 \end{cases}
\]
If \(\rho>0\), define the nonnegative multiplicative function \(g\)
by \(g(1)=1,\ g(p)=0\), and
\[
 g(p^a)=\left(\frac{a+1}{2}\right)^\rho
          -\left(\frac a2\right)^\rho\qquad(a\geq 2).
\]
For \(\rho\leq 0\) take \(g(1)=1\) and \(g(r)=0\) for \(r>1\).
Then
\begin{equation}\label{eq:one-majorant}
 \left(\frac{\tau((Mv)_W)}{\tau(M_W)}\right)^\rho
 \leq \prod_{p\mid v} z_p\sum_{r\mid v}g(r).
\end{equation}
Indeed, if \(p\leq W\), \(p^a\Vert v\) with \(a\geq1\), and
\(p^b\Vert M\), the local quotient before raising to the power
\(\rho\) is \(1+a/(b+1)\). For positive \(\rho\) use the upper bound
\(a+1\) and telescope the sum of \(g(p^j)\). For negative \(\rho\)
use the lower bound \(2\) when \(b=0\), and \(1\) otherwise.
For \(p>W\) the local quotient equals one.

Every \(r\) in the support of \(g\) is powerful, that is, every
prime dividing it occurs to exponent at least two. There are
\(O(t^{1/2})\) such integers up to \(t\), as each is of the form
\(a^2 b^3\) with \(b\) squarefree. For \(r\mid v\) the product
\(g(r)R_C(v)\prod_{p\mid v}z_p\) is \(O_\epsilon(v^\epsilon)\)
for every \(\epsilon>0\), by the elementary divisor bound.
Discarding the congruence and the primality conditions, the part of
\eqref{eq:one-majorant} with \(r>V^{1/3}\) thus contributes at most
\[
 \ll_\epsilon V^{1+\epsilon}
 \sum_{\substack{r>V^{1/3}\\ r\ {\rm powerful}}}\frac1r
 \ll_\epsilon V^{5/6+\epsilon}.
\]
Taking \(\epsilon=1/48\) makes this admissible, since \(V/D\geq V^{7/8}\).

\smallskip
\noindent\textit{Selection of a squarefree divisor.}
For each \(v\) choose the least integer \(i\geq16\) for which
\[
 E_0=\prod_{\substack{p\mid v\\p\leq V^{1/i}}}p\leq V^{1/4}.
\]
Such an \(i\) exists and \(i\leq 1+\log V/\log 2\) for large \(V\).
If \(i=16\), set \(E=E_0\) and \(y=V^{1/16}\). Otherwise put
\(y=V^{1/(i-1)}\). Multiply \(E_0\) successively by the primes
dividing \(v\) in \((V^{1/i},y]\), in increasing order, stopping
as soon as the product exceeds \(V^{1/4}\). The minimality of \(i\)
ensures that this is possible. Denote the resulting product by \(E\).
In either case \(E\) is squarefree, divides \(v\), and has all its
prime factors at most \(y\). Further,
\[
 E\leq V^{1/4+1/16}\leq V^{1/3},
 \qquad E>V^{1/4}\quad\text{if }i>16.
\]
All primes dividing \(v\) but not \(E\) exceed \(V^{1/i}\), so
there are at most \(i\log(2V)/\log V\leq i+2\) of them. With
\(B_0=(1+C/2)\max(1,z)\), it follows that
\begin{equation}\label{eq:one-small-primes}
 R_C(v)\prod_{p\mid v}z_p
 \leq B_0^{i+2}R_C(E)\prod_{p\mid E}z_p.
\end{equation}

\smallskip
\noindent\textit{The sieve on a progression.}
Fix \(i,E,r\) as above with \(r\leq V^{1/3}\), and put
\(K=\operatorname{lcm}(D,E,r)\). The conditions
\(v\equiv u\pmod D,\ E\mid v,\ r\mid v\) are either inconsistent
or specify one residue class modulo \(K\). We have
\[
 K\leq V^{19/24},\qquad V/K\geq V^{5/24}.
\]
Let \(B_1\) be a sufficiently large constant depending only on \(h\).
Write \(\xi=V^{1/(B_1i)}\), and let \(P\) be the product of the primes
\(2h<p\leq\xi\) not dividing \(K\Delta\).
For every \(p\mid P\) we may exclude the \(h\) roots of
\[
 v\prod_{\ell=1}^m (A_\ell v+c_\ell)\equiv0\pmod p.
\]
They are distinct by the definition of \(\Delta\). The root zero
is excluded by the choice of \(E\), and the prime values of the
linear forms exceed \(\xi\) since \(V-H>\xi\). Each squarefree
\(d\mid P\) therefore gives \(h^{\omega(d)}\) simultaneous root
classes modulo \(d\), each meeting the progression in
\(V/(Kd)+O(1)\) integers.

We include the upper bound sieve calculation to make its uniformity
in the omitted primes explicit. Use Selberg's upper bound sieve
\cite{HR} with \(Z=V^{1/24}\). For \(d\mid P\) put
\[
 q(d)=\frac{h^{\omega(d)}}d,\qquad
 G(d)=\prod_{p\mid d}\frac{h}{p-h},\qquad
 G_*=\sum_{\substack{d\mid P\\d\leq Z}}G(d).
\]
Choose real weights \(\lambda_d\) by
\[
 q(d)\lambda_d=\frac{\mu(d)}{G_*}
             \sum_{\substack{f\mid P,\ f\leq Z\\d\mid f}}G(f).
\]
Thus \(\lambda_1=1\) and \(\lambda_d=0\) for \(d>Z\).
Also \(|\lambda_d|\leq1\). Indeed, for each \(a\mid P/d\) with
\(a\leq Z/d\), all \(ae\) with \(e\mid d\) occur in \(G_*\), and
\(\sum_{e\mid d}G(e)=G(d)/q(d)\).
For \(d,e\mid P\) we have
\[
 q(\operatorname{lcm}(d,e))
    =q(d)q(e)\sum_{\ell\mid\gcd(d,e)}\frac1{G(\ell)}.
\]
Moreover, summing the defining formula over \(d\) divisible by
\(\ell\) gives
\(\sum_{\ell\mid d,\ d\mid P}q(d)\lambda_d=\mu(\ell)G(\ell)/G_*\)
for \(\ell\mid P,\ \ell\leq Z\), and zero for \(\ell>Z\).
Consequently
\[
 \sum_{d,e\mid P}\lambda_d\lambda_e q(\operatorname{lcm}(d,e))
 =\frac1{G_*}.
\]
The square of the sum of \(\lambda_d\) over \(d\mid P\) dividing
\(v\prod_{\ell=1}^m(A_\ell v+c_\ell)\) majorizes the indicator of
the sifted set. Expanding the square and using the root counts bounds
the number of \(v\) under consideration by
\[
 \frac{V}{K G_*}
 +O\left(\sum_{\substack{d,e\mid P\\d,e\leq Z}}
 h^{\omega(\operatorname{lcm}(d,e))}\right)
 =\frac{V}{K G_*}+O_h(Z^3),
\]
where \(h^{\omega(n)}\ll_h n^{1/2}\) was used.

Give the divisors \(d\) of \(P\) probabilities proportional to
\(G(d)\). The expectation of \(\log d\) is
\[
 \sum_{p\mid P}\frac{h\log p}{p}\ll h\log(2\xi).
\]
With \(B_1\) large enough this is at most \(\tfrac12\log Z\)
for all sufficiently large \(V\). Markov's inequality gives
\(G_*\geq \tfrac12\prod_{p\mid P}(1-h/p)^{-1}\).
Mertens' estimate, together with
\((1-h/p)^{-1}\leq1+2h/p\) for \(p>2h\), yields
\[
 \frac1{G_*}\ll_h
 \frac{R_{2h}(K|\Delta|)}{(\log(2\xi))^h}.
\]
Since \(Z^3=V^{1/8}\) and \(\log(2\xi)\gg_h L/i\), the upper
bound for the number of \(v\) is therefore
\begin{equation}\label{eq:one-sifted}
 \ll_h \frac{V}{K}\left(\frac iL\right)^h R_{2h}(K|\Delta|).
\end{equation}

\smallskip
\noindent\textit{Summation of the divisors.}
Choose \(B>4\log B_0+4\). Put \(\theta=0\) if \(i=16\) and
\(\theta=B/\log y\) otherwise. For \(i>16\) we may insert the
factor
\[
 \left(\frac{E}{V^{1/4}}\right)^\theta
 =E^\theta\exp\bigl(-B(i-1)/4\bigr)\geq1.
\]
Write \(b_{16}=1\) and \(b_i=\exp(-B(i-1)/4)\) for \(i>16\).
Inserting \eqref{eq:one-small-primes} and \eqref{eq:one-sifted}
into the sum and using \(R_{2h}(K|\Delta|)
\leq R_{2h}(D)R_{2h}(E)R_{2h}(r)R_{2h}(|\Delta|)\), the contribution
for this \(i\) is at most
\begin{equation}\label{eq:one-layer}
 \ll \frac VD\left(\frac iL\right)^h B_0^{i+2} b_i\,
 R_{2h}(D)R_{2h}(|\Delta|)\,\mathcal E_i,
\end{equation}
where, on enlarging the ranges of the nonnegative sums, we may take
\[
 \mathcal E_i=
 \sum_{\substack{E\ {\rm squarefree}\\p\mid E\Rightarrow p\leq y}}
 \sum_{r\geq1}
 \frac{D\,E^\theta R_C(E)R_{2h}(E)R_{2h}(r)g(r)}
      {\operatorname{lcm}(D,E,r)}
 \prod_{p\mid E}z_p.
\]
We evaluate an upper bound by an Euler product. For \(p\nmid D\)
the local factor equals
\[
 1+\one_{p\leq y}\frac{z_p p^\theta}{p}+O_{B,m,C,\rho}(p^{-2}).
\]
Indeed \(p^\theta\leq e^B\) for \(p\leq y\), and if \(p^a\Vert r\)
with \(a\geq2\), the denominator contains \(p^a\) whether or not
\(p\mid E\). The sum of \(g(p^a)p^{-a}\) over \(a\geq2\) is
\(O_\rho(p^{-2})\). For \(p\mid D\) squarefreeness replaces the
denominator \(p^a\) in these terms by \(p^{a-1}\), and the term
with \(p\mid E,\ p\nmid r\) is bounded. The whole factor at such
a prime is \(O_{B,m,C,\rho}(1)\).

For \(i>16\) we have
\[
 \sum_{p\leq y}\frac{p^\theta-1}{p}
 \leq\frac{B e^B}{\log y}\sum_{p\leq y}\frac{\log p}{p}
 \ll_B 1,
\]
and for \(i=16\) the sum vanishes. Thus for a constant \(C_2\geq1\)
the preceding factors give
\begin{align*}
 \mathcal E_i
 &\ll C_2^{\omega(D)}\exp\left(\sum_{p\leq y}\frac{z_p}{p}\right)\\
 &\ll C_2^{\omega(D)} R_{C_2}(M)\log(2y)
       \bigl(\log(2\min(y,W))\bigr)^{z-1}.
\end{align*}
Here the primes \(p\mid M\) for negative \(\rho\) cost at most
\(\exp((1-z)\sum_{p\mid M}1/p)\), which is bounded by \(R_{C_2}(M)\)
on increasing \(C_2\).

Finally \(y\leq V\), and \(V\leq y^i\) gives
\(\log(2\min(V,W))\leq i\log(2\min(y,W))\). Hence the last
logarithmic power in the estimate for \(\mathcal E_i\) is at most
\[
 i^{\max(0,1-z)}
 \bigl(\log(2\min(V,W))\bigr)^{z-1}.
\]
Using \(\log(2y)\leq L\) in \eqref{eq:one-layer}, we are left with
the convergent series
\(\sum_{i\geq16} i^{h+\max(0,1-z)}B_0^{i+2}b_i\).
The factor \(R_{2h}(D)\) is at most \((1+h)^{\omega(D)}\), and
\(R_{2h}(|\Delta|)R_{C_2}(M)\leq R_{C_1}(M|\Delta|)\) for
sufficiently large \(C_1\). This proves the lemma.
\end{proof}

\begin{corollary}\label{cor:poly}
Retain the hypotheses of Lemma~\ref{lem:one} with \(D=1\).
Let \(F_1,\ldots,F_s\) be nonzero polynomials in \(\mathbb Z[t]\)
of degrees at most \(d\), with coefficients of absolute value at
most \((2V)^J\). For each \(\nu\) choose any nonzero coefficient
\(b_\nu\) of \(F_\nu\). Then
\begin{align*}
 &\sum_{\substack{V\leq v<2V\\ A_i v+c_i\in\PP\ (1\leq i\leq m)\\
                  F_\nu(v)\ne0\ (1\leq\nu\leq s)}}
 R_C(v)\left(\frac{\tau((Mv)_W)}{\tau(M_W)}\right)^\rho
 \prod_{\nu=1}^s R_C(|F_\nu(v)|)\\
 &\hspace{7mm}\ll
 \frac{V}{(\log(2V))^m}
 \bigl(\log(2\min(V,W))\bigr)^{2^\rho-1}
 R_{C_1}(M|\Delta|)\prod_{\nu=1}^s R_{C_1}(|b_\nu|).
\end{align*}
The constants may now depend also on \(s,d,J\).
\end{corollary}

\begin{proof}
We may assume \(s\geq1\) and \(V\) large. Write
\(F=\prod_{\nu=1}^s F_\nu\) and \(b=\prod_{\nu=1}^s b_\nu\).
Take \(w=c\log V\) with a fixed \(c>0\) small enough that
\(\prod_{p\leq w}p\leq V^{1/8}\), as is possible by Chebyshev's
estimate. For the terms in the sum we have
\(1\leq |F(v)|\leq (2V)^{O_{s,d,J}(1)}\). The primes exceeding \(w\)
contribute a bounded factor, since
\[
 \sum_{\substack{p\mid F(v)\\p>w}}\frac1p
 \leq \frac{\log |F(v)|}{w\log w}\ll_{s,d,J}1.
\]
For all primes \(p\), we have \((1+C/p)^s\leq1+C_3/p\) for some
\(C_3\) depending only on \(s,C\). Removing the primes dividing
\(b\) and expanding the remaining product gives
\[
 \prod_{\nu=1}^s R_C(|F_\nu(v)|)
 \ll \prod_{\nu=1}^s R_{C_3}(|b_\nu|)
 \sum_{\substack{D\mid\prod_{p\leq w,\ p\nmid b}p\\D\mid F(v)}}
       \frac{C_3^{\omega(D)}}{D}.
\]
For \(p\nmid b\) each factor of \(F\) is nonzero as a polynomial
modulo \(p\). Thus \(F\) has at most \(sd\) roots modulo \(p\).
The Chinese remainder theorem bounds the number of classes modulo
each \(D\) in the sum by \(\max(1,sd)^{\omega(D)}\).
For each class apply Lemma~\ref{lem:one}, dropping the conditions
\(F_\nu(v)\ne0\) after expansion. All the resulting factors depending
on \(D\) sum to at most
\[
 \prod_p\left(1+\frac{C_1 C_3\max(1,sd)}{p^2}\right)\ll 1.
\]
Increasing \(C_1\) to include \(C_3\) completes the proof.
\end{proof}

\section{Divisor tuples and the ends of the range}\label{sec:bounds}

For functions of $n$ we shall use the notation
\[
 \langle f\rangle_X=\frac{L}{X}
      \sum_{\substack{X<n\le2X\\n+b\in\PP}}f(n).
\]
The prime number theorem gives $\langle 1\rangle_X\to1$.
In this section $k$ denotes the number of divisors under consideration.
It need not be the order of the moment.

\subsection*{The factorization associated with a tuple}

Write $[k]=\{1,\ldots,k\}$. Given an ordered tuple of divisors
$d_1,\ldots,d_k$ of $n$, we associate to it positive integers $v_S$,
one for each $S\subseteq[k]$, including $\varnothing$. At a prime
$p^e\Vert n$, put one factor $p$ into $v_{S_h}$ for each $1\le h\le e$,
where
\[
 S_h=\{i\in[k]:v_p(d_i)\ge h\}.
\]
The sets $S_h$ decrease under inclusion. It follows that
\begin{equation}\label{eq:canonical}
 n=\prod_{S\subseteq[k]}v_S,\qquad
 d_i=\prod_{S\ni i}v_S,\qquad
 (v_S,v_T)=1\quad\text{if }S,T\text{ are incomparable}.
\end{equation}
Conversely, at each prime the sets indexing the factors divisible
by that prime form a chain. List them in decreasing order, repeating
$S$ exactly $v_p(v_S)$ times. Membership of $i$ then occurs in
precisely the first $v_p(d_i)$ positions. This recovers the sets
$S_h$ and proves uniqueness. We call tuples satisfying
\eqref{eq:canonical} canonical. For $k=0$ we simply have
$v_\varnothing=n$.

\begin{lemma}\label{lem:box}
Let $V_S$ be powers of two with $V_S\ge1$ and consider canonical
tuples in a box $V_S\le v_S<2V_S$. Fix $0\le j\le k$ and impose
the conditions $d_i+a\in\PP$ for $1\le i\le j$, with the tested
divisors pairwise distinct and strictly less than $n$. We may
also impose $n+b\in\PP$. For each tested product $M$ among
$n,d_1,\ldots,d_j$, let $V(M)$ be the largest $V_S$ occurring in
its factorization in \eqref{eq:canonical}. If $\rho$ is real,
$z=2^\rho$, $C\ge0$ and $2\le W\le\infty$, then
\begin{equation}\label{eq:box}
 \sum_{\text{tuples}}\tau(n_W)^\rho R_C(n)
 \ll
 \prod_S\left\{V_S\bigl(\log(2\min(V_S,W))\bigr)^{z-1}\right\}
 \prod_{M\ {\rm tested}}\frac1{\log(2V(M))}.
\end{equation}
The implied constant is independent of the box and $W$.
\end{lemma}

\begin{proof}
Order the variables by decreasing $V_S$, resolving ties in any fixed
way. We sum them successively in this order. Each prime condition is
used at the first variable occurring in its product. Thus when $v$
is being summed, the conditions to be used are of the form
$A_i v+c_i\in\PP$, where $c_i=a$ or $b$, and the $A_i$ are monomials
in the variables still to be summed.

For every tuple counted, the determinants of any two forms used
at this step are nonzero. For two divisors a zero determinant would
give equal divisors, since $a\ne0$. For $n$ and $d_i$, a zero
determinant would give $n/d_i=b/a$ and hence
\[
             n+b=(n/d_i)(d_i+a).
\]
This is impossible since $n/d_i$ is an integer exceeding one and
both tested values are prime. These nonvanishing conditions involve
only later variables. We may therefore drop the coprimality and
distinctness restrictions in taking upper bounds, retaining the
nonvanishing of the determinants required at every step.

Let $H$ be the product of all the later variables. Before summing
$v$ we write
\[
 \tau((Hv)_W)^\rho=
 \tau(H_W)^\rho
 \left(\frac{\tau((Hv)_W)}{\tau(H_W)}\right)^\rho .
\]
Initially we also use $R_C(n)\le\prod_S R_C(v_S)$.
Lemma~\ref{lem:one} with $D=1$ supplies the factor in
\eqref{eq:box} belonging to $v$ and one logarithmic denominator for
each form used here. The extra factors in the bound are products of
$R_{C'}$ evaluated at the absolute values of nonzero polynomials in
the remaining variables. Indeed $H$, the slopes and the determinants
are all such polynomials. Their degrees, coefficients and number
are bounded in terms of the fixed data.

We explain why this last property suffices to continue the argument.
At a later step write each such polynomial as a polynomial in $v$.
If it vanishes identically after the later variables are fixed, the
nonvanishing condition excludes that tuple. Otherwise select one
nonzero coefficient. There are only boundedly many choices, which
may be treated separately, retaining the nonvanishing of the selected
coefficient. Every later variable is at most $2V$ when $v$ is
summed in $[V,2V)$. Hence the coefficients have size at most
$(2V)^J$ for a fixed $J$. Corollary~\ref{cor:poly} now applies.
It leaves factors of the same kind evaluated at the selected
coefficients and at the new slopes, determinants and product $H$.
Multiple factors can be combined by increasing $C'$, since for
fixed $u$ one has $(1+C'/p)^u\le1+C''/p$. This proves the asserted
property inductively. At the last step only fixed nonzero integers
remain in these factors. Multiplying the resulting bounds proves
\eqref{eq:box}.
\end{proof}

\begin{corollary}\label{cor:full}
Let $X<n\le2X$ and let the first $j$ divisors be distinct, proper
and larger than $X^\varepsilon$, where $0<\varepsilon<1$ is fixed.
The other $k-j$ divisors are unrestricted. Then
\begin{equation}\label{eq:full}
 \sum_{n,d_1,\ldots,d_k}
 \tau(n)^\rho R_C(n)\vartheta(n+b)
        \prod_{i=1}^j\vartheta(d_i+a)
 \ll X L^{2^k z-1},\qquad z=2^\rho.
\end{equation}
The factor $\vartheta(n+b)$ may be omitted. If some $v_S<X^\delta$,
where $0<\delta<2^{-k-1}$, the bound for these tuples may be
multiplied by $(\delta+1/L)^z$, uniformly in $\delta$.
\end{corollary}

\begin{proof}
In each box meeting the prescribed ranges, the logarithm of a
positive tested value is $O_{a,b,k}(\log(2V(M)))$, since the product
has at most $2^k$ factors. Apply Lemma~\ref{lem:box} with $W=\infty$.
Write $V_S=2^{h_S}$. The product of the $V_S$ is between
$2^{-2^k}X$ and $2X$, so that a largest $h_S$ is of order $L$.
After the other indices have been chosen there are only $O_k(1)$
choices for this largest one. Its logarithmic weight is $O(L^{z-1})$.
Each of the other indices contributes at most
\[
        \sum_{0\le h\ll L}(1+h)^{z-1}\ll_z L^z .
\]
This proves \eqref{eq:full}. If $v_S<X^\delta$, its index cannot
be a largest one for $X$ sufficiently large. The same sum for this
index is $O_z((1+\delta L)^z)$. Summing over the finitely many choices
of $S$ proves the last assertion.
\end{proof}

\subsection*{Bounds on shorter logarithmic intervals}

For $1\le U\le\log(2X)$ put
\[
 Y_U(n)=\sum_{\substack{d\mid n,\ d<n\\e^U<d\le e^{2U}}}
                       \one_{d+a\in\PP},
 \qquad D_U(n)=\tau(n_{e^{2U}}).
\]
It is important here to use only the prime factors up to $e^{2U}$
in the auxiliary divisor weight. Put $(y)_0=1$ and
$(y)_j=y(y-1)\cdots(y-j+1)$ for $j\ge1$.

\begin{lemma}\label{lem:short}
For every fixed integer $j\ge0$ and every real $\rho$ we have
\begin{equation}\label{eq:falling}
       \langle D_U^\rho (Y_U)_j\rangle_X
           \ll U^{2^j\,2^\rho-1-j}.
\end{equation}
Consequently, for every fixed $s>0$, writing $Q=2^s$ and
$\beta=Q-1-s$, we have
\begin{equation}\label{eq:short}
              \langle Y_U^s\rangle_X\ll_s U^\beta .
\end{equation}
\end{lemma}

\begin{proof}
The falling factorial counts ordered, distinct divisors. Use
Lemma~\ref{lem:box} with $k=j$, $W=e^{2U}$ and $C=0$. In any box
meeting the conditions, $\log(2V(n))\gg_j L$ and
$\log(2V(d_i))\gg_j U$. Thus the prime conditions cost at most
a factor $O_j(L^{-1}U^{-j})$. Again a largest index has only
$O_j(1)$ choices when the others have been fixed, and
$\log(2\min(V(n),W))\asymp_j U$. Every nonempty coordinate
divides one of the $d_i$ and so is at most $e^{2U}$. If the empty
coordinate is not the largest, its scale is bounded by one of
these scales as well. Hence all the $2^j-1$ other indices contribute
$O(U^z)$ each, where $z=2^\rho$, and the largest contributes
$O(U^{z-1})$. Multiplication by $L/X$ proves \eqref{eq:falling},
also when $j=0$.

For $m=\lfloor s\rfloor$ or $\lfloor s\rfloor+1$ we claim that
\begin{equation}\label{eq:integer-upper}
        \langle D_U^{s-m} Y_U^m\rangle_X\ll U^{Q-1-m}.
\end{equation}
For $m=0$ this is \eqref{eq:falling} with $j=0$. For $m\ge1$,
expand $y^m$ as a nonnegative linear combination of $(y)_j$,
$1\le j\le m$, by grouping the $m$ positions according to equal
values. In \eqref{eq:falling} with $\rho=s-m$, the difference of
the exponents at $j+1$ and $j$ is $2^j2^{s-m}-1\ge0$ for $j\ge1$,
because $s-m\ge-1$. The term $j=m$ therefore gives the asserted
bound. If $s$ is an integer, \eqref{eq:short} follows at once.
Otherwise put $m=\lfloor s\rfloor$, $\theta=s-m$. The pointwise
identity
\[
 Y_U^s=
 (D_U^{s-m}Y_U^m)^{1-\theta}
 (D_U^{s-m-1}Y_U^{m+1})^\theta
\]
and H\"older's inequality give \eqref{eq:short} from the two
bounds in \eqref{eq:integer-upper}. We take $y^0=1$ also at $y=0$.
\end{proof}

We shall also need the corresponding estimate with all divisors
above a fixed power of $X$. Write
\[
 Y(n;\varepsilon)=\sum_{\substack{d\mid n,\ d<n\\d>X^\varepsilon}}
                          \one_{d+a\in\PP}.
\]
For $m=\lfloor s\rfloor+1$ we have
\begin{equation}\label{eq:UI}
 \big\langle \tau(n)^{s-m}Y(n;\varepsilon)^m\big\rangle_X
       \ll_{s,\varepsilon} L^{Q-1-m}.
\end{equation}
Indeed apply \eqref{eq:full} with $k=j$ to each falling factorial,
dividing by a factor $\gg_\varepsilon L$ for each logarithmic
prime weight, and multiplying by $L/X$. The bound at index $j$
is $O_\varepsilon(L^{2^j2^{s-m}-1-j})$. The same comparison of
exponents proves \eqref{eq:UI}.

\begin{corollary}\label{cor:tails}
For $0<s<1$ and $D\ge e^2$ we have
\begin{equation}\label{eq:small-tail}
 \left\langle
 \left(\sum_{\substack{d\mid n,\ d<n\\ d>D}}\one_{d+a\in\PP}\right)^s
 \right\rangle_X\ll_s(\log D)^\beta .
\end{equation}
For $s>1$ we have
\begin{align}
 \langle \omega_a^*(n)^s\rangle_X&\ll_s L^\beta,\label{eq:all-upper}\\
 \limsup_{X\to\infty} L^{-\beta}
 \big\langle|\omega_a^*(n)-Y(n;\varepsilon)|^s\big\rangle_X
       &\ll_s \varepsilon^\beta .\label{eq:large-tail}
\end{align}
\end{corollary}

\begin{proof}
Strict convexity of $2^s-1-s$, with zeros at $0$ and $1$, gives
$\beta<0$ in the first range and $\beta>0$ in the second.
Take $U=1,2,4,\ldots$ in \eqref{eq:short}. If $s<1$, subadditivity
of $x^s$ on the positive half-line bounds the left side of
\eqref{eq:small-tail} by a constant times
$\sum_{U\ge(\log D)/2} U^\beta$ over these powers of two.
The series is bounded by a constant times its first term.
For $s>1$ use Minkowski's inequality instead. The $s$-norm for
the sum of the blocks with $U\le H$ is at most
\[
       \sum_{U\le H}\langle Y_U^s\rangle_X^{1/s}
          \ll_s H^{\beta/s}\qquad(1\le H\le\log(2X)).
\]
Divisors $d\le e$ and the divisor $n$ itself contribute $O(1)$ to
the norm. Taking $H=\log(2X)$ and $H=\varepsilon L$, respectively,
proves both assertions.
\end{proof}

\section{Orders at most one}\label{sec:lower}

Suppose first that $0<s<1$. For fixed $D$ let $W_D$ be the expression
in \eqref{eq:W} with the sum restricted to $d\le D$. For $n>D$ put
\[
       W_D(n)=\one_{a=b}+
                \sum_{\substack{d\mid n,\ d\le D\\d+a\in\PP}}1.
\]
On writing $r=n+b$, the condition $d\mid n$ is exactly
$r\equiv b\pmod d$. Consequently $W_D(n)$ is determined by $r$
modulo the least common multiple of the positive integers up to
$D$. This modulus is fixed. By the prime number theorem for
arithmetic progressions, the limiting distribution of the residue
of $r$ is uniform on the reduced classes. Thus
\begin{equation}\label{eq:fixed}
       \lim_{X\to\infty}\langle W_D(n)^s\rangle_X=\EE W_D^s.
\end{equation}
This argument gives joint convergence for any fixed finite
collection of cutoffs, by using the largest of the moduli.

For $D'>D\ge e^2$ take $X>D'$. The difference
$W_{D'}(n)-W_D(n)$ counts only proper divisors. Applying
\eqref{eq:small-tail} and then taking $X\to\infty$ gives
\[
       \EE (W_{D'}-W_D)^s\ll_s(\log D)^\beta .
\]
As $D'\to\infty$, monotone convergence proves the same estimate
with $W_{a,b}$ in place of $W_{D'}$. In particular $W_{a,b}$ is
finite almost surely and has finite $s$th moment.

The divisor $n$ requires separate consideration. If $a=b$, its
contribution is identically one on the shifted primes and is
already included in $W_D(n)$. If $a\ne b$, the simultaneous
conditions $n+a,n+b\in\PP$ hold for $O_{a,b}(X/L^2)$ integers
in our interval, by Lemma~\ref{lem:one} with the two distinct
linear forms, $D=M=1$ and $\rho=C=0$. It follows from
$|u^s-v^s|\le |u-v|^s$ for $u,v\ge0$ and \eqref{eq:small-tail} that, for $X>D$,
\[
 \left|\langle \omega_a^*(n)^s\rangle_X-
           \langle W_D(n)^s\rangle_X\right|
   \ll_s (\log D)^\beta+L^{-1}.
\]
Taking $X\to\infty$ in \eqref{eq:fixed} and then $D\to\infty$ proves
\begin{equation}\label{eq:less}
           \langle\omega_a^*(n)^s\rangle_X\longrightarrow
               \EE W_{a,b}^s .
\end{equation}

To see positivity, for each $p\mid b$ choose a residue different
from $0$ and $a$ modulo $p$. Such a residue exists also at $2$
if $2\mid b$, since $a$ is then even. The Chinese remainder theorem
and Dirichlet's theorem give a prime $q>a$ in the prescribed classes.
If $|b|=1$ any sufficiently large prime will do. The integer $d=q-a$
is coprime to $b$, so the event $U\equiv b\pmod d$ has probability
$1/\varphi(d)>0$. In fact, the first moment of $W_{a,b}$ is infinite. Run $q$
through the primes in the same reduced residue class, taking all
large primes when $|b|=1$. By monotone convergence,
\[
 \EE W_{a,b}\ \ge\ \sum_q\frac1{\varphi(q-a)}
          \ \ge\ \sum_q\frac1{q-a}=\infty ,
\]
where the last assertion follows by partial summation from the
prime number theorem for this fixed progression. Thus the limiting
variable can have all positive moments below one without having
a finite mean.

At $s=1$ we use Fan's first-moment theorem
\cite[Theorem~2.2]{Fan}. In our notation its leading coefficient is
\[
 \prod_{p\nmid a}\left(1+\frac{1}{(p-1)^2}\right)
 \prod_{\substack{p\mid b\\p\nmid a}}
           \frac{(p-1)(p-2)}{(p-1)^2+1}.
\]
For $p\mid a$ the factor in \eqref{eq:singular} at $s=1$ is one.
For $p\mid b$, $p\nmid a$, it is $(p-2)/(p-1)$. At the remaining
primes, using $\sum_{e\ge1} e p^{-e}=p/(p-1)^2$ gives
$1+1/(p-1)^2$. This identifies the coefficient with
$\mathfrak S_1(a,b)$ and proves the middle assertion of
\eqref{eq:main}.

\section{Transfer on the interior}\label{sec:transfer}

The order in which we treat the primality conditions will be important.
The variable \(v_\varnothing\) occurs in \(n\) and in none of the \(d_i\).
Once we have treated \(n+b\), we can use \(v_{\{i\}}\) for \(d_i+a\).
The difficulty is that a sieve condition already imposed on \(n+b\)
would still depend on \(v_{\{i\}}\). We shall average that condition
over a prime factor of \(v_\varnothing\) before proceeding to the
other forms.

For a nonzero integer \(c\) and \(M\ge1\) define
\[
 D_{c,w}(M)=\prod_{\ell\le w}
  \frac{\ell}{\ell-1}
  \frac{\#\{t\in\mathbb F_\ell^\times:tM+c\ne0\}}{\ell-1},
\]
where products indexed by \(\ell\) run over primes and the
inequality inside the braces is in \(\mathbb F_\ell\). This is the normalized
proportion of unit classes surviving the conditions at primes up
to \(w\) when the product \(M\) is multiplied by a unit at each
such prime.

\begin{proposition}\label{prop:transfer}
Fix \(s>1\), \(Q=2^s\), integers \(0\le j\le k\), and \(\delta>0\).
Let \(L=\log X\). Sum over the canonical tuples \((v_S)_{S\subseteq[k]}\)
with
\[
 n=\prod_{S\subseteq[k]}v_S\in(X,2X],\qquad
 d_i=\prod_{S\ni i}v_S,\qquad v_S\ge X^\delta .
\]
Thus \(v_S\) and \(v_T\) are coprime whenever \(S,T\) are incomparable
under inclusion. We may further restrict each \((\log d_i)/L\) to a
fixed interval. Let \(F\) be a bounded function of the valuations of
\(n\) at a fixed finite set of primes. For every sufficiently large
fixed \(B\), with \(w=L^B\), we have
\begin{align*}
 &\sum_{(v_S)}\tau(n)^{s-k}F(n)\,
       \vartheta(n+b)\prod_{i=1}^j\vartheta(d_i+a)\\
 &\qquad =
   \sum_{(v_S)}\tau(n)^{s-k}F(n)\,
       D_{b,w}(n)\prod_{i=1}^j D_{a,w}(d_i)
       +o\bigl(XL^{Q-1}\bigr).
\end{align*}
Here \(a,b\) are fixed nonzero integers and \(\vartheta\) is the
logarithm on primes and zero elsewhere. The assertion includes \(k=0\),
when the only variable is \(v_\varnothing=n\).
\end{proposition}

\begin{proof}
Write \(\alpha=s-k\), \(z=2^\alpha\), \(m=2^k\), so that \(mz=Q\),
and put \(\lambda=\log L\). We may suppose \(|F|\le1\).
Two elementary
facts will be used repeatedly. For \(M\mid n\),
\begin{equation}\label{eq:transfer-local}
 0\le D_{c,w}(M)\ll_c R_2(n),\qquad
 D_{c,w}(uM)=D_{c,w}(M)\quad\text{if }P^-(u)>w .
\end{equation}
Indeed the factor at \(\ell\nmid Mc\) equals
\(1-1/(\ell-1)^2\), and every other factor is at most
\(\ell/(\ell-1)\). The second assertion follows by permutation of
the nonzero residues. We also use the following bounds for fixed \(A,C\ge0\),
\[
 D_{c,w}(M)\le \prod_{\ell\le w}(1-1/\ell)^{-1}\ll_B\lambda,\qquad
 \sum_{n\le Y}\tau(n)^A R_C(n)\ll_{A,C}
 Y(\log(2Y))^{2^A-1}.
\]
The latter follows from \cite[Theorem~1.1]{Pollack} with no classes
excluded, since the value at a prime \(\ell\) is \(2^A(1+C/\ell)\).

We replace the factors in the order \(n+b,d_1+a,\ldots,d_j+a\).
Denote the sums immediately before and after one replacement by
\(S_{\rm old}(F)\) and \(S_{\rm new}(F)\). We prove, for each sufficiently
large fixed \(R\), that
\begin{equation}\label{eq:transfer-step}
 |S_{\rm old}(F)-S_{\rm new}(F)|
 \ll e^{-R} S_{\rm new}(1)+o_R(XL^{Q-1}),
\end{equation}
where the implied constant of the first term is independent of \(R\).
The parameter \(R\) occurs only in the final application of the
fundamental lemma. In particular \(B\) will be independent of \(R\).

\subsection*{The bands and the selected variable}

At the current step write \(M+c\) for the form in question and \(v\)
for the variable to be used. Thus \((M,c,v)\) is either
\((n,b,v_\varnothing)\) or \((d_i,a,v_{\{i\}})\). Every other
primality condition still to be treated is independent of \(v\).
Split \(M+c\) into dyadic intervals
\[
                    y<M+c\le 2y .
\]
Only \(O(L)\) intervals occur, with \(\log y\asymp_\delta L\).
We use the standard bands of \cite[Section~2]{Hughes} at scale \(y\).
For definiteness take the dilation parameter \(2\),
\(\kappa=1/8\) and the upper exponent \(1/4\). Thus
\[
 w_1=(\log y)^{1/8},\qquad w_{i+1}=16w_i,\qquad
 \mathcal P_i=(e^{w_i},e^{2w_i}]\cap\PP ,
\]
ending with the last \(N\) such that \(2w_N\le(\log y)^{1/4}\).
All band primes exceed \(w\) for sufficiently large \(X\), and
Mertens' theorem gives
\begin{equation}\label{eq:transfer-band-mass}
 \sum_{i=1}^N\sum_{p\in\mathcal P_i}\frac1p
   =N\log 2+O(1)=\frac1{32}\log L+O_\delta(1).
\end{equation}

We record precisely the estimate we use. By
\cite[Theorem~12]{Hughes}, for each fixed \(A>0\) there are \(K\)
and \(B_0\) such that, for each \(K\)-element set \(T\) of band
indices and
\(\mathcal A_T=\{\prod_{i\in T}p_i:p_i\in\mathcal P_i\}\),
\begin{equation}\label{eq:transfer-hughes}
 \sum_h\left|\sum_{\substack{u\in\mathcal A_T\\y<uh+c\le2y}}
   \xi(u)(\Lambda-\Lambda_w)(uh+c)\right|
     \ll_{A,c}y(\log y)^{-A},
 \qquad
 \Lambda_w(l)=\prod_{\ell\le w}\frac{\ell}{\ell-1}
                         \one_{\ell\nmid l}.
\end{equation}
Here \(\xi(u)=\prod_{p\mid u}\xi(p)\), \(|\xi(p)|\le1\).
The hypothesis on the two exponents holds since
\(1/8<\min(1/4,(1-2/4)/3)\). The shift in that theorem is \(-c\). Its range
\((\log y)^{B_0}\le w\le\exp((\log y)^{1-\kappa})\)
contains \(L^B\) for every fixed \(B>B_0+1\), once \(X\) is large.
We choose the saving \(A\) below. The argument will only use that
\(K\) is fixed.

\subsection*{The contribution from too few bands}

Call \(v\) marked if it has a prime factor in at least \(K\)
different bands. We claim that the unmarked part of either sum in
\eqref{eq:transfer-step} is \(o(XL^{Q-1})\), even in absolute value.
In this estimate we may bound each \(D\) by \(O_B(\lambda)\).
Subdivide all variables into dyadic intervals \((V_S,2V_S]\).
There are \(O(L^{m-1})\) boxes, since
\(2^{-m}X<\prod_S V_S\le 2X\), and \(V_S\ge X^\delta/2\).
In each box only \(O_k(1)\) choices of \(y\) occur.
We keep the corresponding bands but may drop the other interval and
coprimality restrictions in this upper bound.

For clarity, consider the summation of a variable \(v'\in(V,2V]\)
when the product of the remaining variables is \(H\). Extract
\(\tau(H)^\alpha\) and apply \cite[Theorem~1.1]{Pollack} to the
nonnegative multiplicative function
\[
 f_H(l)=\left(\frac{\tau(Hl)}{\tau(H)}\right)^\alpha .
\]
We recall the bound in the precise form used here. If \(f\) is
nonnegative and multiplicative, with \(f(p^a)\le C_1^a\) and
\(f(l)\le C_2(\eta)l^\eta\) for every \(\eta>0\), we may remove
\(\nu(p)\le1\) nonzero residue classes at each \(p\le2V\).
Writing a prime on the sum for these exclusions, the bound is
\[
       \sum_{V<l\le2V}' f(l)
          \ll\frac{V}{\log V}
              \exp\left(\sum_{p\le2V}\frac{f(p)-\nu(p)}p\right).
\]
Here the endpoint and length in Pollack's theorem are \(2V,V\),
and its lower exponent may be taken to be \(1/4\).
The function \(f_H\) is multiplicative because its local quotient
at \(p^e\) is \((1+e/(v_p(H)+1))^\alpha\). It is bounded there by
\((e+1)^{|\alpha|}\) and on all integers by \(\tau(l)^{|\alpha|}\).
Thus the two growth hypotheses hold uniformly in \(H\).
Moreover \(f_H(p)=z\) for \(p\nmid H\), and the other prime values
are bounded. Uniformly for \(H\ll_k X\),
\(\sum_{p\mid H}1/p\ll\log(2\lambda)\), by splitting at \(L\).
Consequently
\[
             \sum_{p\le 2V}\frac{f_H(p)}p
              = z\log\log V+O_{s,k}(\log(2\lambda)).
\]
When \(v'\) is the unmarked variable, choose at most \(K-1\)
exceptional bands and forbid the prime factors of every other band.
This is effected by multiplying \(f_H\) by a coprimality indicator.
All band primes are below \(V^{1/2}\). By
\eqref{eq:transfer-band-mass} the last prime sum is decreased by
at least \((z/32)\log L-O_{s,k,K,\delta}(\log(2\lambda))\).
There are \(O_K((1+\lambda)^K)\) possible exceptional sets.

If there is a prime test \(\vartheta(Cv'+c')\) at this summation,
exclude the one nonzero root of \(Cv'+c'\) at each
\(p\le V^{1/2}\) with \(p\nmid Cc'\). The tested value exceeds
\(V^{1/2}\), and \(C\ll_k X\). Thus the sum of the reciprocals of
the sieving primes is at least
\(\log\log V-O_{a,b,k}(\log(2\lambda))\).
The resulting factor \(1/\log V\) pays for the logarithm in
\(\vartheta\). In all cases Pollack's bound for this variable is
\[
 \ll V(\log V)^{z-1}\lambda^{O(1)}
 \begin{cases}
 L^{-z/32},&\text{if the unmarked restriction is imposed},\\
 1,&\text{otherwise}.
 \end{cases}
\]
Here and below the exponents on \(\lambda\) may depend on fixed
parameters. We sum \(v_\varnothing\) first, then the singletons,
then the remaining variables. At every stage there is at most one
remaining test involving the variable being summed. The extracted
factor \(\tau(H)^\alpha\) is exactly the weight for the next stage.
Summing the boxes gives
\[
 \ll X L^{m-1+m(z-1)-z/32}\lambda^{O(1)}
       =o(XL^{Q-1}).
\]
This argument also applies when the current test is bounded by
\(\Lambda_w\ll_B\lambda\).

\subsection*{Separating the marked factor}

For a positive integer \(r\), let \(\omega_i(r)\) count its distinct
prime factors in \(\mathcal P_i\). Put
\[
 \rho_T(r)=
 \prod_{i\in T}\frac{1}{1+\omega_i(r)}
 \prod_{\substack{i<\max T\\ i\notin T}}\one_{\omega_i(r)=0}.
\]
By \cite[Lemma~14]{Hughes}, when no band prime divides \(v\) twice,
\[
 \one_{v\ {\rm marked}}=
 \sum_{|T|=K}\ \sum_{\substack{v=ur\\u\in\mathcal A_T}}\rho_T(r).
\]
For every \(v\) the inner sum for a given \(T\) is at most one.
Indeed, a nonzero term forces \(T\) to consist of the first \(K\)
occupied bands. For each selected band the number of choices of the extracted
prime is \(\omega_i(v)\). If no prime in that band occurs twice,
then \(1+\omega_i(r)=\omega_i(v)\), and in general
\(1+\omega_i(r)\ge\omega_i(v)\). This gives both assertions.
There are \(O_K((1+\lambda)^K)\) choices of \(T\).

We give details on the exceptional tuples, since removing a marked
factor from \(v\) changes the coprimality conditions. The integers
\(n\le 2X\) divisible by \(p^2\) for some prime
\(p>\exp(c_\delta L^{1/8})\) number
\(O(X\exp(-c_\delta L^{1/8}))\), with \(c_\delta>0\) small enough to
cover all the bands in use. Even without the coprimality conditions
there are at most \(\tau_m(n)\) ordered factorizations of \(n\)
into the \(m\) variables, where \(\tau_m\) is the \(m\)-fold divisor
function. The sum of any fixed power of \(\tau(n)\tau_m(n)\) up to
\(2X\) is \(O(XL^{O(1)})\), for example by domination by a fixed
higher divisor function. Cauchy's inequality therefore makes the
exceptional contribution \(O_D(XL^{-D})\) for every fixed \(D\).
This remains true after expansion, since each inner sum is at most
one and \(\tau(n/u)^\alpha\le\tau(n)^{|\alpha|}\).

Off this exceptional set we have \((u,n/u)=1\), and hence
\[
          \tau(n)^\alpha=z^K\tau(n/u)^\alpha.
\]
The coprimalities involving \(v=ur\) may be imposed on \(r\)
in its place. The fixed valuations in \(F\) are unchanged, as are
all the preceding \(D\)-factors by \eqref{eq:transfer-local}.
For example, on treating \(d_i+a\) the earlier factor
\(D_{b,w}(n)\) can be written \(D_{b,w}(n/u)\). Every other
divisor still tested is itself unchanged, because its product
in \eqref{eq:canonical} does not contain \(v_{\{i\}}\).
After these substitutions we restore the exceptional tuples with
the error just estimated. In particular the coefficient no longer
contains a restriction \((u,n/u)=1\).

It is also permissible to use \(\Lambda(M+c)\) in place of
\(\vartheta(M+c)\) in the marked sum. In a dyadic interval of
scale \(y\), \(O(y^{1/2}\log(2y))\) higher prime powers occur.
For each possible \(M\) there are at most \(2X/M\) multiples \(n\)
up to \(2X\), and \(y\gg X^\delta\). The bound
\(\tau_m(n)\tau(n)^{|\alpha|}=X^{o(1)}\), together with the bounds
on the expansion, gives a total error \(O(X^{1-\delta/2+o(1)})\).

\subsection*{The cofactor estimate with interval restrictions}

Fix \(y,T\) and all variables that do not occur in \(M\). Write \(t\)
for the product of these fixed variables, with \(t=1\) for the empty
product. The remaining variables, after taking \(u\) out of \(v\),
have product \(h\), so
\[
                   M=uh,\qquad n=tuh,\qquad t\le 4X/y .
\]
For each ordered factorization of \(h\) under consideration, the
restrictions on \(u\) other than \(u\in\mathcal A_T\) and
\(y<uh+c\le2y\) amount to a single interval, possibly empty.
Indeed every product in an interval restriction is either fixed
or a fixed positive multiple of \(u\). All the other coefficients
are independent of \(u\). The interval may depend on the entire
factorization of \(h\), and we must separate it before using
\eqref{eq:transfer-hughes}.

We separate the interval by Fourier inversion on the logarithmic
scale. Intersect the interval with \([1,2X]\) and let its integer
points be \(l,\ldots,l'\). Convolve the indicator of
\([\log(l-1/2),\log(l'+1/2)]\) with a smooth probability density
supported in \([-X^{-3},X^{-3}]\), obtained by dilation of a fixed
smooth function. At \(\log u\), for every positive integer \(u\),
this gives the original indicator exactly. Fourier inversion writes
it as \(\int_{\mathbb R} b(\xi)u^{i\xi}\,d\xi\), where, uniformly
in the endpoints,
\[
        |b(\xi)|\ll \min\{L,|\xi|^{-1},X^3|\xi|^{-2}\}.
\]
Indeed the transform of an interval of length \(O(L)\) is
\(O(\min(L,|\xi|^{-1}))\). One integration by parts in the
transform of the smoothing density supplies the further factor
\(O(X^3/|\xi|)\) for \(|\xi|>X^3\). Splitting at \(1/L\)
and \(X^3\) shows that the displayed majorant has integral \(O(L)\). We use \(b=0\) for the empty
interval. For every real \(\xi\), \(u^{i\xi}\) is a permitted
multiplicative coefficient in \eqref{eq:transfer-hughes}.

Here are the bounds needed to group these integrals by \(h\).
For a fixed outside tuple, the sum of the absolute coefficients of
the factorizations of \(h\), before inserting \(b(\xi)\), is
\begin{equation}\label{eq:transfer-coeff}
                   \ll L^{j+2}\tau(t)^J\tau(h)^J
\end{equation}
for a fixed integer \(J\) depending only on \(s,k\).
This follows from the bound \(\tau_m(h)\) for their number,
\(\tau(th)^\alpha\le(\tau(t)\tau(h))^{|\alpha|}\), and the bounds
on the other tests. In particular \(J\) does not depend on \(K\)
or \(B\). The factor \(z^K\) is absorbed in the implied constant.

For \(\tau(h)\le L^P\), Fourier inversion followed by
\eqref{eq:transfer-hughes} bounds the error in replacing \(\Lambda\)
by \(\Lambda_w\), for this outside tuple and \(y,T\), by
\[
             \ll \tau(t)^J y L^{j+3+PJ-A}.
\]
For \(\tau(h)>L^P\) we use absolute values, bounding the error by
\[
 \ll \tau(t)^J L^{j+4-P}
                  \sum_{uh\le 3y}\tau(h)^{J+1}
 \ll \tau(t)^J y L^{j+4-P+O_J(1)} .
\]
For the second inequality, we used
\[
 \sum_{uh\le3y}\tau(h)^{J+1}
   \le 3y\sum_{h\le3y}\frac{\tau(h)^{J+1}}h
   \ll_J y L^{2^{J+1}},
\]
by partial summation. The sum of \(\tau(t)^J\) over the possible outside tuples is
\(\ll (X/y)L^{O_{J,m}(1)}\), by the same divisor moment estimate,
since the multiplicity at \(t\) is at most \(\tau_m(t)\le\tau(t)^m\).
For the empty outside tuple there is only \(t=1\), and \(X/y\gg1\). There are \(O(L)\) choices
of \(y\), and \(O_K((1+\lambda)^K)\) choices of \(T\).
We may thus prescribe a saving \(O(XL^{-2})\) by taking \(P\)
sufficiently large first, then \(A\) sufficiently large in terms of
\(P,J,k\), and finally \(B>B_0+1\). This order is legitimate since
for each fixed \(K\) the number of sets \(T\) is \(L^{o(1)}\).
The resulting marked sum with \(\Lambda_w\) has its original,
unsmoothed interval conditions.

\subsection*{Averaging the sieve over one band prime}

Choose one index of \(T\), say its least, and write \(u=u'p\)
with \(p\) in the chosen band. Fix \(u'\), the outside tuple and
the full factorization of \(h\). We have to sum
\(\Lambda_w(u'hp+c)\) over primes \(p\) in an interval \(I\)
contained in the chosen band. All other weights are independent of
\(p\). If the interval is nonempty, its upper endpoint \(P_1\)
satisfies
\[
       \exp((\log y)^{1/8})\le P_1\le\frac{3y}{hu'} .
\]
Write \(\pi(I)\) for the number of primes in \(I\).
We claim, uniformly in the quantities just fixed, that for any
fixed \(E>0\),
\begin{align}
 \sum_{p\in I\cap\PP}\Lambda_w(u'hp+c)
  &=\pi(I)D_{c,w}(h)
     +O\bigl(e^{-R}\pi(I)D_{c,w}(h)\bigr)
     +O_{R,E}(P_1L^{-E}).\label{eq:transfer-band-sieve}
\end{align}
In particular this estimate imposes no lower bound on the length
of \(I\).

All primes in the chosen band, and all prime factors of \(u'\),
exceed \(w\). If \(\ell\le w\) divides both \(h\) and \(c\), the
left side and \(D_{c,w}(h)\) vanish. The same holds when \(hc\)
is odd, by the factor at \(2\). In the remaining cases a prime
\(\ell\le w\) dividing exactly one of \(h,c\) excludes no reduced
class for \(p\bmod\ell\). Every \(\ell\nmid hc\) excludes precisely
one reduced class. Accordingly put
\[
       g(\ell)=\frac{\one_{\ell\nmid hc}}{\ell-1}
       \quad(\ell\le w),
\]
and extend multiplicatively to squarefree integers composed of
these primes. Here \(g(2)=0\). For a squarefree modulus \(d\)
formed from primes with \(g(\ell)>0\), the excluded congruences
taken together specify a single reduced class modulo \(d\).
The number of primes in this class in \(I\) is
\(\pi(I)g(d)+r_d\).

For \(d\le w^R\) the prime Siegel--Walfisz theorem
\cite[Chapter~5]{IK} at the two endpoints gives
\[
               \sum_{d\le w^R}|r_d|\ll_{R,E}P_1L^{-E-2},
\]
where only moduli of the indicated kind are used. Indeed the
logarithm of either endpoint is \(\gg_\delta L^{1/8}\),
whereas \(w^R=L^{BR}\), and we may choose an arbitrarily large
fixed logarithmic saving. Including or omitting an endpoint costs
at most one per modulus. For \(2\le u_0<v_0\le w\), Mertens'
theorem gives
\[
 \prod_{u_0\le\ell<v_0}(1-g(\ell))^{-1}
 \le \frac{\log v_0}{\log u_0}
             \left(1+O\left(\frac1{\log u_0}\right)\right)
\]
uniformly, since the product is largest when every odd prime
in the interval contributes. The dimension-one fundamental lemma
of the sieve \cite{HR}, at level \(w^R\), now counts the surviving
primes with main term \(\pi(I)\prod_{\ell\le w}(1-g(\ell))\),
relative error \(O(e^{-R})\) for sufficiently large \(R\), and
additive error \(O(\sum |r_d|)\). Multiplication by
\(\prod_{\ell\le w}(1-1/\ell)^{-1}\) gives
\eqref{eq:transfer-band-sieve}. In this application the constant in
the relative error is absolute.

For completeness, the endpoint errors can be summed before
any short intervals are discarded. By \eqref{eq:transfer-coeff}
their total for one outside tuple and \(y,T\) is at most
\[
 \ll_{R,E} \tau(t)^J y L^{j+2-E}
     \sum_{h\le 3y}\frac{\tau(h)^J}{h}
     \sum_{u'\le 3y}\frac1{u'}
 \ll_{R,E}\tau(t)^J y L^{-E+O_{J,k}(1)} .
\]
There is no multiplicity in \(u'\), since the bands are disjoint.
Summing as before and taking \(E\) large makes this \(O_R(XL^{-2})\)
in total. This choice of \(E\) has no effect on \(B\).

\subsection*{Restoring the original sums}

Since \(D_{c,w}(h)=D_{c,w}(uh)\), the main term in
\eqref{eq:transfer-band-sieve} restores the sum over the chosen
prime with the new test \(D_{c,w}(M)\). Reverse the substitutions
for the coprimalities, the divisor weight and \(F\), with the
previously estimated error on tuples containing a band prime
square. Summing \(\rho_T(r)\) restores the marked indicator.
Adding the unmarked tuples costs \(o(XL^{Q-1})\).
The relative error in \eqref{eq:transfer-band-sieve} is bounded
in exactly the same way with absolute values and \(F\) replaced by
\(1\), because all the other factors are nonnegative. This proves
\eqref{eq:transfer-step}.

Finally the sum with all factors replaced and \(F=1\) is
\[
  \ll_{a,b,k}\sum_{X<n\le2X}\tau(n)^s R_C(n)
    \ll_{a,b,k,s} XL^{Q-1}
\]
for a fixed \(C=C(k)\), by \eqref{eq:transfer-local} and the
bound \(\tau(n)^k\) for the number of canonical tuples above \(n\).
Applying \eqref{eq:transfer-step} backwards with \(F=1\) shows
that every intermediate sum with \(F=1\), divided by \(XL^{Q-1}\),
has bounded upper limit independently of large \(R\). Summing
\eqref{eq:transfer-step} over the \(j+1\) replacements, taking
\(X\to\infty\) first and then \(R\to\infty\), proves the proposition.
\end{proof}

\section{Removing the restrictions on the factors}\label{sec:global}

Fix $s>1$ and $0<\varepsilon<1$. On $[0,2]$ put
\[
 h_\varepsilon(t)=
 \begin{cases} t^{-1},&t>\varepsilon,\\0,&0\le t\le\varepsilon.\end{cases}
\]
The reciprocal logarithm will remove the logarithmic weight in
$\vartheta(d+a)$. For an ordered tuple of divisors put
\[
 H_\varepsilon(d_1,\ldots,d_k)=
         \prod_{i=1}^k h_\varepsilon(\log d_i/L).
\]
All products over an empty index set have value one. The following
form of the comparison allows repetitions among the divisors.

\begin{proposition}\label{prop:global}
Let $k\ge0$, $0\le j\le\min(2,k)$, and let $F$ be any bounded
function of the valuations of $n$ at finitely many fixed primes.
Define
\begin{align*}
 S(X)&=\sum_{X<n\le2X}\tau(n)^{s-k} F(n)\vartheta(n+b)
       \sum_{\substack{d_1,\ldots,d_k\mid n\\d_i<n\ (1\le i\le j)}}
           H_\varepsilon(d_1,\ldots,d_k)
               \prod_{i=1}^j\vartheta(d_i+a),\\
 S_y(X)&=\sum_{X<n\le2X}\tau(n)^{s-k} F(n)D_{b,y}(n)
       \sum_{d_1,\ldots,d_k\mid n}
           H_\varepsilon(d_1,\ldots,d_k)
               \prod_{i=1}^jD_{a,y}(d_i).
\end{align*}
Here each $d_i$ ranges independently over the divisors of $n$.
Then, with $Q=2^s$,
\begin{equation}\label{eq:fixedmodel}
     \lim_{y\to\infty}\limsup_{X\to\infty}
       \frac{|S(X)-S_y(X)|}{XL^{Q-1}}=0 .
\end{equation}
\end{proposition}

\begin{proof}
We may assume $|F|\le1$. First suppose $j=2$ and $d_1=d_2$.
There are at most $\tau(n)^{k-2}$ choices of the remaining divisors.
Since $\vartheta(d+a)^2\ll L\vartheta(d+a)$, the absolute
contribution to $S(X)$ is at most a constant depending on
$\varepsilon,k$ times
\[
 L\sum_{X<n\le2X}\tau(n)^{s-2}\vartheta(n+b)
      \sum_{\substack{d\mid n,\ d<n\\d>X^\varepsilon}}\vartheta(d+a)
 \ll X L^{Q/2}.
\]
Here we applied Corollary~\ref{cor:full} with just one divisor and
$\rho=s-2$. This is $o(XL^{Q-1})$ because $Q>2$. This is the only
collision that needs to be removed. Equalities involving untested
divisors remain permissible.

For the terms with distinct tested divisors use the canonical
factorization \eqref{eq:canonical}. Let $0<\delta<2^{-k-1}$.
Corollary~\ref{cor:full} with $\rho=s-k$ bounds the part where
any $v_S<X^\delta$ by
\[
       O_{\varepsilon,k,s}\bigl(XL^{Q-1}
                 (\delta+1/L)^{Q/2^k}\bigr).
\]
For the sum $S_w(X)$ with $w=L^B$ the same bound holds for all
tuples meeting this boundary, including those with repeated or
nonproper divisors. Indeed the product of the $D$-factors is
$O_{a,b,k}(R_C(n))$ for some $C$, by \eqref{eq:transfer-local}.
Apply the version of Corollary~\ref{cor:full} with no prime
conditions. On the remaining tuples every divisor $d_i$ is proper
because $v_\varnothing>1$. If $d_i=d_l$ with $i\ne l$, their valuations at every prime
are equal, so every set $S_h$ in the construction of
\eqref{eq:canonical} contains either both indices or neither.
This would force $v_{\{i\}}=1$, which is excluded on the interior.
Thus the $d_i$ are distinct.

On $(\varepsilon,2]$ approximate $1/t$ uniformly to within $\eta$
by a step function on a finite partition into intervals. Set the
approximant equal to zero on $[0,\varepsilon]$. For $0<\eta<1$
the error in the product of the $k$ factors is $O_{k,\varepsilon}(\eta)$
and is supported on tuples with every $d_i>X^\varepsilon$.
The preceding bounds without the boundary restriction show that
the cost in either sum is $O_{k,s,\varepsilon}(\eta XL^{Q-1})$.
Proposition~\ref{prop:transfer} applies to each product of interval
indicators. We choose $B$ sufficiently large for that proposition.
Consequently
\begin{equation}\label{eq:bounddelta}
 \limsup_{X\to\infty}\frac{|S(X)-S_w(X)|}{XL^{Q-1}}
       \ll_{k,s,\varepsilon}\delta^{Q/2^k}+\eta .
\end{equation}
The constants on the right come entirely from the upper bounds and
are independent of $B,\delta,\eta$.

We finally compare the cutoffs $w$ and $y$, where $y$ is fixed
and exceeds $2+|ab|$. Eventually $w\ge y$. For $p>y$ with
$p\nmid n$, each additional local factor is $1-1/(p-1)^2$.
For $p\mid n$ it is $1+O(1/p)$. By telescoping the products one
prime at a time and using \eqref{eq:transfer-local} on each partial
product, their difference is bounded by
\[
       \ll R_C(n)\left(\frac1y+
                   \sum_{\substack{p\mid n\\p>y}}\frac1p\right).
\]
This argument does not require division by any factor at a small
prime. Summing over the divisors costs at most
$\varepsilon^{-k}\tau(n)^k$. For the terms with $p\mid n$ write
$n=pm$ and use $\tau(pm)^s\le Q\tau(m)^s$ and
$R_C(pm)\le (1+C/p)R_C(m)$. We obtain
\begin{align*}
 \sum_{n\le2X}\tau(n)^s R_C(n)
        \sum_{\substack{p\mid n\\p>y}}\frac1p
 &\ll \sum_{y<p\le2X}\frac1p
           \sum_{m\le 2X/p}\tau(m)^sR_C(m)\\
 &\ll XL^{Q-1}\sum_{p>y}\frac1{p^2}
 \ll \frac{XL^{Q-1}}{y}.
\end{align*}
The term $1/y$ satisfies the same bound by the ordinary divisor
moment estimate used in Section~\ref{sec:transfer}. Combining this
with \eqref{eq:bounddelta} gives an upper bound
$O_{k,s,\varepsilon}(\delta^{Q/2^k}+\eta+1/y)$ for the inner upper
limit in \eqref{eq:fixedmodel}. The auxiliary $B$ has disappeared.
Taking $\delta,\eta$ arbitrarily small and then $y\to\infty$ proves
the assertion.
\end{proof}

\section{The distribution of the logarithms of divisors}\label{sec:law}

We shall need the joint distribution of several divisors chosen from
the same integer. The dependence between their sizes persists in the
limit. It is convenient to describe it by a single random partition
of the unit interval.

Let $s>1$, put $Q=2^s$, and write
\[
 H_p=\sum_{e=0}^{\infty}\frac{(e+1)^s}{p^e},
 \qquad
 A_s=\frac{1}{\Gamma(Q)}\prod_{p\in\PP}
       \left(1-\frac1p\right)^Q H_p .
\]
The product converges to a positive number, since
$H_p=1+Q/p+O_s(p^{-2})$. Recall that $U_1,U_2,\ldots$ are independent
$\operatorname{Beta}(1,Q)$ variables, with density
$Q(1-u)^{Q-1}$ on $0<u<1$. Put
\[
 P_j=U_j\prod_{h<j}(1-U_h),\qquad P=(P_j)_{j\ge1}.
\]
The sum of the $P_j$ is one almost surely. Indeed, the part remaining
after $m$ steps is $\prod_{j\le m}(1-U_j)$, which decreases to zero
almost surely since its expectation is $(Q/(Q+1))^m$.
Independently of $P$, take independent Bernoulli variables $B_j$ of
parameter $1/2$, and put
\[
 Z=\sum_{j\ge1}B_jP_j .
\]
For a given $P$, let $Z_1,\ldots,Z_k$ be independent copies of $Z$
obtained by using a fresh sequence of Bernoulli variables for each copy.

For each prime $p$ take an integer-valued random variable $E_p$ with
\[
 \Pr(E_p=e)=\frac{(e+1)^s}{p^e H_p},\qquad e=0,1,\ldots .
\]
Take these variables independently over the primes. Given the $E_p$,
let $E_{p,i}$, $1\le i\le k$, be independent over all $p$ and $i$,
each uniform on $\{0,\ldots,E_p\}$. This whole collection of
valuations is independent of the partition and the Bernoulli variables.

\begin{lemma}\label{lem:law}
Let $k\ge0$ be fixed, let $L=\log X$, and for each $n$ choose
$d_1,\ldots,d_k$ independently and uniformly from the positive
divisors of $n$. Write $\mathbb E_n$ for expectation over these
choices. For any fixed finite set $\mathcal P$ of primes, put
\[
 \mathcal V=\bigl(v_p(n),v_p(d_1),\ldots,v_p(d_k)\bigr)_{p\in\mathcal P},
 \qquad
 \mathcal E=\bigl(E_p,E_{p,1},\ldots,E_{p,k}\bigr)_{p\in\mathcal P}.
\]
If $F$ is continuous on $[0,2]^k$ and $G$ is any bounded function
of the indicated valuations, then
\begin{align*}
 &\lim_{X\to\infty}\frac{1}{X L^{Q-1}}
 \sum_{X<n\le2X}\tau(n)^s
 \mathbb E_n\left[
 F\left(\frac{\log d_1}{L},\ldots,\frac{\log d_k}{L}\right)
 G(\mathcal V)\right] \\
 &\hspace{35mm}= A_s\,\mathbb E F(Z_1,\ldots,Z_k)\,
                         \mathbb E G(\mathcal E).
\end{align*}
The assertion for $k=0$ is read with $F$ constant.
Equivalently, if $(T_S)_{S\subseteq[k]}$ has the Dirichlet
distribution with all $2^k$ parameters equal to $Q/2^k$, then
\[
 (Z_i)_{1\le i\le k}\ \stackrel{\mathrm{law}}{=}\
 \left(\sum_{S\ni i}T_S\right)_{1\le i\le k}.
\]
\end{lemma}

\begin{proof}
We first give the divisor calculation. Put $z=Q/2^k$ and let $d_z$
denote the coefficients of $\zeta(w)^z$ in $\Re w>1$. Thus
$d_z(p^e)=\Gamma(z+e)/(\Gamma(z)e!)$. We use the classical
Selberg--Delange estimate, in the form of \cite[(1.1)]{GK},
\begin{equation}\label{eq:law-dz}
 \sum_{m\le Y}d_z(m)
 =\frac{Y(\log Y)^{z-1}}{\Gamma(z)}
   +O_z\bigl(Y(\log Y)^{z-2}\bigr)\qquad (Y\ge 2).
\end{equation}
In particular, partial summation gives
$\sum_{m\le Y}d_z(m)/m\sim (\log Y)^z/\Gamma(z+1)$.
We shall use both estimates also with $z$ replaced by $Q$.

Consider first unrestricted positive integers $m_S$, one for each
$S\subseteq[k]$, including the empty set. Give the tuple weight
$\prod_S d_z(m_S)$ and require $X<\prod_S m_S\le2X$.
The sum of the weights is
\[
 \sum_{X<m\le2X}d_Q(m)\sim\frac{X L^{Q-1}}{\Gamma(Q)},
\]
since $2^kz=Q$. After division by this total weight, the vector
$(\log m_S/L)_S$ converges in distribution to $(T_S)_S$.

To see this, suppose first that $k\ge1$. For $S\ne\varnothing$
write $t_S=\log m_S/L$, and set
$t_{\varnothing}=1-\sum_{S\ne\varnothing}t_S$.
Take a continuous function of the nonempty coordinates supported
on a compact subset of the region where all $t_S$, including
$t_{\varnothing}$, are positive. On this support
\[
 Y=\frac{X}{\prod_{S\ne\varnothing}m_S}
   =X^{t_{\varnothing}}\ge X^\eta
\]
for some $\eta>0$. It follows from \eqref{eq:law-dz} that, uniformly
on this support,
\[
 \sum_{Y<m_{\varnothing}\le2Y}d_z(m_{\varnothing})
 =(1+o(1))\frac{Y(Lt_{\varnothing})^{z-1}}{\Gamma(z)} .
\]
In each of the remaining coordinates the harmonic sum above gives
the weak convergence, on bounded intervals, of
\[
 L^{-z}\sum_{m\ge1}\frac{d_z(m)}{m}\,
       \delta_{\log m/L}
 \quad\text{to}\quad \frac{t^{z-1}}{\Gamma(z)}\,dt ,
\]
where $\delta_u$ denotes unit point mass at $u$. Taking the product
of these measures gives the limiting probability density
\[
 \frac{\Gamma(Q)}{\Gamma(z)^{2^k}}
 \prod_{S\subseteq[k]} t_S^{z-1}
 \prod_{S\ne\varnothing}dt_S
\]
on the open simplex. Its integral is one by the Dirichlet integral.
Consequently compact subsets of the open simplex capture arbitrarily
nearly the whole mass, even when $z<1$. Also
$\log m_{\varnothing}/L=t_{\varnothing}+O(1/L)$.
This proves the stated convergence for all continuous tests of the
full vector. For $k=0$ the sole coordinate tends uniformly to one.

We now relate this calculation to the canonical factors $v_S$.
At a prime $p$ write $e=v_p(n)$ and $f_i=v_p(d_i)$.
For $1\le h\le e$, the $h$th copy of $p$ is assigned to the set
\[
 S_h=\{i\in[k]\colon f_i\ge h\}.
\]
Thus the local exponent of $v_S$ is the number of occurrences of
$S$ in this list. In particular $n=\prod_S v_S$ and
$d_i=\prod_{S\ni i}v_S$. In the sum of the lemma each ordered
tuple of divisors receives weight $\tau(n)^{s-k}$. Its local
generating series, with an indeterminate $x_S$ for each $S$, is
\[
 C_p(\mathbf x)=
 \sum_{e\ge0}(e+1)^{s-k}
 \sum_{0\le f_1,\ldots,f_k\le e}
       \prod_{h=1}^{e} x_{S_h}.
\]
For now let $G$ be the indicator of prescribed values of all the
entries of $\mathcal V$, or let $G=1$. In the former case retain
only the prescribed term at each $p\in\mathcal P$. We continue to
write $C_p$ for the resulting local series.

At an unrestricted prime the constant term is one and the part of
degree one is $z\sum_S x_S$. Hence
\[
 R_p(\mathbf x)= C_p(\mathbf x)\prod_S(1-x_S)^z
\]
has no terms of degree one at such a prime. There are $(e+1)^k$ choices of the $f_i$. Hence the sum of
the absolute values of the coefficients of degree $e$ in $C_p$ is
at most $(e+1)^k(e+1)^{s-k}=(e+1)^s$. The binomial series for the remaining factors are
absolutely convergent in the open unit disc. It follows that for
any fixed $\sigma>1/2$ the absolute sum of the nonconstant terms
of $R_p$ at $|x_S|=p^{-\sigma}$ is $O_{s,k,\sigma}(p^{-2\sigma})$
outside the finite set of prescribed primes. At each prescribed prime
the absolute sum is finite as well. Accordingly the coefficients
$g(\mathbf h)$ obtained by multiplying the $R_p$, with the exponent
of $x_S$ at $p$ interpreted as $v_p(h_S)$, satisfy
\begin{equation}\label{eq:law-abs}
 \sum_{\mathbf h}\frac{|g(\mathbf h)|}{(\prod_S h_S)^\sigma}
 <\infty\qquad(\sigma>1/2).
\end{equation}

Comparing coefficients in
$C_p(\mathbf x)=R_p(\mathbf x)\prod_S(1-x_S)^{-z}$
expresses the sum in the lemma, before normalization, as
\[
 \sum_{\mathbf h}g(\mathbf h)
 \sum_{X/H<\prod_S m_S\le 2X/H}
 \left(\prod_S d_z(m_S)\right)
 F\left(\left(\frac{\sum_{S\ni i}\log(h_Sm_S)}{L}\right)_{i=1}^k\right),
 \qquad H=\prod_S h_S .
\]
For fixed $\mathbf h$, replacing $X$ by $X/H$ in the simplex
calculation changes the logarithmic scale by $O_{\mathbf h}(1)$.
The terms $\log h_S/L$ tend to zero. After division by $XL^{Q-1}$
the inner sum thus tends to
\[
 \frac{1}{H\Gamma(Q)}
 \mathbb E F\left(\left(\sum_{S\ni i}T_S\right)_{i=1}^k\right).
\]
The normalized inner sum is $O_{s,k}(\|F\|_\infty/H)$ uniformly
for $H\le 2X$. This follows from $Q>1$ and the estimate
$\sum_{m\le u}d_Q(m)\ll_Q u(1+\log u)^{Q-1}$ for $u\ge1$.
For $H>2X$ the sum is empty.
Dominated convergence now follows from \eqref{eq:law-abs}.

When $G=1$, the remaining factor is
\[
 \frac{1}{\Gamma(Q)}\sum_{\mathbf h}\frac{g(\mathbf h)}{H}
 =\frac{1}{\Gamma(Q)}\prod_p R_p(p^{-1},\ldots,p^{-1})
 = A_s .
\]
Prescribing $e,f_1,\ldots,f_k$ at $p$ multiplies it by
\[
 \frac{(e+1)^{s-k}p^{-e}}{H_p}
 =\Pr(E_p=e)\,(e+1)^{-k}
 \qquad (0\le f_i\le e),
\]
and an inadmissible prescription contributes zero. This gives the
asserted independence and the full joint mass at each prescribed
tuple. To pass to any bounded $G$, restrict first to $e\le M$ at
all prescribed primes. If $\mathcal P$ is empty there is nothing to prove.
For $F=1$ the normalized mass of the
discarded tuples tends to
$A_s\Pr(\max_{p\in\mathcal P}E_p>M)$, by subtracting a finite
sum from the unrestricted mass. This tends to zero as $M\to\infty$,
and bounds the limiting truncation error for general $F,G$ after
multiplication by $\|F\|_\infty\|G\|_\infty$.

It remains to identify the simplex law with the random partition
in the statement. For each $j$, let $R_j\subseteq[k]$ consist of
the copies for which the $j$th Bernoulli variable is one. The
$R_j$ are independent and uniform on the $2^k$ subsets, independently
of $P$. Put $T'_S=\sum_{j\colon R_j=S}P_j$.
Deleting the first part of the partition and rescaling gives
\[
 T'\ \stackrel{\mathrm{law}}{=}\
 U_1\mathbf e_{R_1}+(1-U_1)T'',
\]
where $\mathbf e_S$ is the coordinate unit vector at $S$ and $T''$
is an independent copy of $T'$, independent of $U_1,R_1$.
This equation determines a unique probability law on the simplex.
Indeed, iterate with the same $U_j,R_j$ for two candidate laws.
After $m$ steps the distance in the sum norm is bounded by
$2\prod_{j\le m}(1-U_j)$, which tends to zero almost surely.

For $k\ge1$ let $T$ have the Dirichlet density obtained above.
For fixed $S$, the vector $U_1\mathbf e_S+(1-U_1)T$, with
$U_1$ independent of $T$, has the same Dirichlet parameters with
the parameter at $S$ increased by one. To verify this, normalize
independent gamma variables of shape $z$ and common rate one by
their sum. Their proportions have law $T$ and are independent of
their sum, which has shape $Q$. Adding an independent gamma variable
of shape one and rate one to the $S$th coordinate before normalization
gives just the displayed mixture, since its share of the new total
has the $\operatorname{Beta}(1,Q)$ law. The resulting density relative
to the original one is $Qt_S/z$. Averaging over $S$ gives density
one, since $2^kz=Q$ and $\sum_S t_S=1$. The unique law is therefore
that of $T$. Finally $Z_i=\sum_{S\ni i}T'_S$, which proves the
identification. For $k=0$ the simplex consists of a single point.
\end{proof}

\section{Passage to a real moment}\label{sec:finish}

We retain $s>1$, $Q=2^s$ and a fixed $0<\varepsilon<1$. We shall
apply the preceding distribution theorem after the prime conditions
have been removed. For a function $f$ of $n$ define the finite measure
\[
 \mu_X[f]=\frac1{X L^{Q-1}}\sum_{X<n\le2X}
                    \vartheta(n+b)\tau(n)^s f(n).
\]
It is convenient to leave this measure unnormalized. Define the two
divisor averages
\begin{align*}
 A_X(n)&=\frac1{\tau(n)}\sum_{\substack{d\mid n\\d<n}}
          h_\varepsilon(\log d/L)\vartheta(d+a),\\
 B_X(n)&=\frac1{\tau(n)}\sum_{d\mid n}h_\varepsilon(\log d/L).
\end{align*}
Uniformly for $d>X^\varepsilon$ the ratio $\log(d+a)/\log d$
equals $1+O_{a,\varepsilon}(X^{-\varepsilon}/L)$. Hence
\begin{equation}\label{eq:recover}
 A_X(n)=\left(1+O_{a,\varepsilon}(X^{-\varepsilon}/L)\right)
            \frac{L}{\tau(n)}Y(n;\varepsilon).
\end{equation}
The second average is at most $1/\varepsilon$. In the notation
of Section~\ref{sec:law} its limiting counterpart is
\[
               T_\varepsilon=\EE[h_\varepsilon(Z)\mid P].
\]

\subsection*{The local factors}

For a nonnegative integer $e$ the factor of $D_{c,y}(n)$ at a prime
$p\le y$ with $v_p(n)=e$ is
\[
 u_{c,p}(e)=\left(1-\frac1p\right)^{-1}
 \begin{cases}
  \rho_c(p),&e=0,\\
  \one_{p\nmid c},& e\ge1.
 \end{cases}
\]
In a uniformly chosen divisor of $n$ the exponent of $p$ is uniform
between $0$ and $e$. Thus the mean of this local factor for a divisor,
with shift $a$, is
\begin{equation}\label{eq:gp}
 g_p(e)=\frac1{e+1}\sum_{f=0}^e u_{a,p}(f)
 =\left(1-\frac1p\right)^{-1}
     \frac{\rho_a(p)+e\one_{p\nmid a}}{e+1}.
\end{equation}
Write $E=(E_p)_p$ for the independent valuations in
Lemma~\ref{lem:law}, and put
\[
 V_y(E)=\prod_{p\le y}u_{b,p}(E_p),\qquad
 G_y(E)=\prod_{p\le y}g_p(E_p).
\]
We use $G_y(n)$ for the same product at the actual valuations of $n$.
For a function $F$ of finitely many valuations we shall use the same
convention for $F(E)$ and $F(n)$.

Both products have limits, denoted by $V$ and $G$, almost surely
and in every positive moment. To prove this, observe that for
$p\nmid ab$ and $E_p=0$ both factors equal $1-1/(p-1)^2$.
For $p\nmid ab$ and $E_p\ge1$ the factors differ from one by
$O(1/p)$. Since $\Pr(E_p>0)=O_s(1/p)$, the sum
$\sum_{p:E_p>0}1/p$ is finite almost surely by taking expectations.
This proves convergence, with the convention that a zero factor
makes the product zero. Moreover, all the partial products are
bounded by a fixed multiple of $\prod_{p:E_p>0}(1+2/p)$.
For each $t>0$ independence gives
\[
 \EE\prod_{p:E_p>0}(1+2/p)^t
 =\prod_p\left(1+\Pr(E_p>0)((1+2/p)^t-1)\right)<\infty.
\]
The assertion about moments follows by dominated convergence.

\begin{proposition}\label{prop:mixed}
For every fixed integer $k\ge0$, $0\le j\le\min(k,2)$, and every
bounded function $F$ of finitely many valuations, one has
\begin{equation}\label{eq:mixed}
 \lim_{X\to\infty}\mu_X[F(n)A_X^j B_X^{k-j}]
       =A_s\,\EE[T_\varepsilon^k]\,\EE[F(E)VG^j].
\end{equation}
Zeroth powers in this formula are one.
\end{proposition}

\begin{proof}
On expanding the divisor sums, the expression on the left before
taking the limit is precisely $S(X)/(XL^{Q-1})$ in
Proposition~\ref{prop:global}. That proposition permits us to use
$S_y(X)$ instead, provided we take the limit in $X$ for fixed $y$
and then let $y\to\infty$.

For fixed $y$, the arithmetic factors belong to the finite set of
valuations in Lemma~\ref{lem:law}, enlarged to include those in $F$.
The weight $\tau(n)^{s-k}$ amounts to giving $n$ weight $\tau(n)^s$
and choosing its $k$ divisors independently and uniformly.
The test $\prod_i h_\varepsilon(t_i)$ is bounded. Its discontinuities
lie on hyperplanes $t_i=\varepsilon$ of limiting probability zero.
Indeed the one-coordinate law in Lemma~\ref{lem:law} is
$\operatorname{Beta}(Q/2,Q/2)$, which has a density. For instance,
one can replace $h_\varepsilon$ by a continuous function agreeing
with it outside an interval of width $2\eta$ about $\varepsilon$.
The error is bounded by a constant times the mass of the union of
the corresponding strips, which tends to zero as $\eta\downarrow0$.
Thus the lemma applies to this test.

Conditionally on $P$, the logarithmic coordinates are independent,
so their product test has conditional expectation $T_\varepsilon^k$.
Conditionally on the $E_p$, each tested divisor contributes
$G_y(E)$ by \eqref{eq:gp}, independently of the other choices.
The factor for $n+b$ is $V_y(E)$. The logarithmic coordinates
are independent of this entire finite collection of valuations
in the limit. We have therefore proved
\[
 \lim_{X\to\infty}\frac{S_y(X)}{XL^{Q-1}}
  = A_s\,\EE[T_\varepsilon^k]\,
                      \EE[F(E)V_y(E)G_y(E)^j].
\]
The domination established above permits $y\to\infty$, proving
\eqref{eq:mixed}.
\end{proof}

\subsection*{Mean-square approximation and uniform integrability}

With $k=0$ and $F=1$, \eqref{eq:mixed} gives
$\mu_X[1]\to A_s\EE V$. For fixed $y$ apply the same formula with
$k=2$ and $(j,F)=(2,1),(1,G_y),(0,G_y^2)$. Combining the three
limits yields
\begin{equation}\label{eq:mean-square}
 \lim_{X\to\infty}\mu_X[(A_X-G_y(n)B_X)^2]
     = A_s\,\EE[T_\varepsilon^2]\,\EE[V(G-G_y(E))^2].
\end{equation}
The right side tends to zero as $y\to\infty$. In particular, the
prime conditions have been eliminated from the divisor average at
a cost that can be made arbitrarily small in mean square.

To pass to a real power, we first determine the limit against a
bounded Lipschitz function $\phi$ on $[0,\infty)$. For fixed $y$,
both $G_y(n)B_X$ and $G_y(E)T_\varepsilon$ lie in
\[
 \left[0,\ \varepsilon^{-1}
              \prod_{p\le y}(1-1/p)^{-1}\right].
\]
For every nonnegative integer $k$ the limit for the $k$th power
of $G_y(n)B_X$ is given by \eqref{eq:mixed} with $j=0$ and
$F=G_y^k$. By polynomial approximation on the displayed compact
interval and boundedness of $\mu_X[1]$, it follows that
\[
   \lim_{X\to\infty}\mu_X[\phi(G_y(n)B_X)]
    = A_s\,\EE[V\phi(G_y(E)T_\varepsilon)].
\]
The expectations here and below are over the independent partition
and valuations together. On the other hand, Cauchy's inequality gives
\[
 |\mu_X[\phi(A_X)-\phi(G_y(n)B_X)]|
 \le \operatorname{Lip}(\phi)\,
        \mu_X[1]^{1/2}\mu_X[(A_X-G_y(n)B_X)^2]^{1/2}.
\]
Taking the upper limit in $X$ and then letting $y\to\infty$ in
\eqref{eq:mean-square} proves
\begin{equation}\label{eq:weak}
       \lim_{X\to\infty}\mu_X[\phi(A_X)]
          = A_s\,\EE[V\phi(GT_\varepsilon)].
\end{equation}

There is a further estimate needed here, since $x^s$ is unbounded.
Take $m=\lfloor s\rfloor+1$, so $s<m\le s+1$. By
\eqref{eq:recover} and \eqref{eq:UI},
\begin{align*}
 \mu_X[A_X^m]
 &\ll_{a,\varepsilon,m} L^{m-Q+1}
           \big\langle \tau(n)^{s-m}Y(n;\varepsilon)^m\big\rangle_X\\
 &\ll_{a,b,s,\varepsilon}1.
\end{align*}
For $R\ge1$, the contribution of $A_X>R$ to $\mu_X[A_X^s]$
is at most $R^{s-m}\mu_X[A_X^m]$. We can therefore apply
\eqref{eq:weak} to the bounded Lipschitz function
$\phi(x)=\min(x^s,R^s)$ and let $R\to\infty$. Independence of
the valuations and the partition gives
\begin{equation}\label{eq:real}
       \lim_{X\to\infty}\mu_X[A_X^s]
       = A_s\,\EE[VG^s]\,\EE[T_\varepsilon^s].
\end{equation}
For clarity, the arbitrarily high powers used in polynomial
approximation involved only $B_X$ and finitely many local factors.
The asymptotic calculation for $A_X$ used powers at most two.
The higher power of $A_X$ used for truncation required only an
upper bound.

\subsection*{Evaluation of the arithmetic factor}

The distribution of $E_p$ gives
\begin{align*}
 H_p\EE[u_{b,p}(E_p)g_p(E_p)^s]
 &=\left(1-\frac1p\right)^{-s-1}
 \left\{\rho_b(p)\rho_a(p)^s\right.\\[-2pt]
 &\hspace{18mm}\left.{}
   +\one_{p\nmid b}\sum_{e\ge1}
       \frac{(\rho_a(p)+e\one_{p\nmid a})^s}{p^e}\right\}.
\end{align*}
Indeed the factor $(e+1)^s$ in the probability cancels the
denominator $(e+1)^s$ in \eqref{eq:gp}. Multiply over $p$, including
the factors $(1-1/p)^Q$ in $A_s$. By the convergence already proved,
\begin{equation}\label{eq:arithmetic}
             A_s\EE[VG^s]=\frac{\mathfrak S_s(a,b)}{\Gamma(Q)} .
\end{equation}
No division by a local density has been used. This is relevant
when a density at $2$ vanishes for some valuations.

\subsection*{Completion of the proof of Theorem~\ref{thm:main}}

Since $\log(n+b)=L+O_b(1)$ on our interval for large $X$,
\eqref{eq:recover} gives
\[
 \mu_X[A_X^s]=
 (1+O_{a,b,s,\varepsilon}(1/L))L^{-\beta}
               \langle Y(n;\varepsilon)^s\rangle_X,
       \qquad \beta=Q-1-s .
\]
Consequently \eqref{eq:real} and \eqref{eq:arithmetic} imply
\begin{equation}\label{eq:cutoff}
 \lim_{X\to\infty}L^{-\beta}\langle Y(n;\varepsilon)^s\rangle_X
     =\frac{\mathfrak S_s(a,b)}{\Gamma(Q)}
                  \EE[T_\varepsilon^s] .
\end{equation}
As $\varepsilon\downarrow0$, the random variables $T_\varepsilon$
increase almost surely to $\EE[Z^{-1}\mid P]$, by conditional
monotone convergence and $\Pr(Z=0)=0$. The left side of
\eqref{eq:cutoff} is bounded independently of $\varepsilon$
by \eqref{eq:all-upper}. Since $\mathfrak S_s(a,b)>0$, monotone
convergence proves that $\mathfrak I_s$ in \eqref{eq:I} is finite.
It is positive since $0<Z\le1$ almost surely.

By the reverse triangle inequality in $L^s$ and \eqref{eq:large-tail},
\begin{align*}
 \limsup_{X\to\infty}
 L^{-\beta/s}\left|
 \langle\omega_a^*(n)^s\rangle_X^{1/s}
       -\langle Y(n;\varepsilon)^s\rangle_X^{1/s}\right|
 &\ll_s\varepsilon^{\beta/s}.
\end{align*}
Letting $\varepsilon\downarrow0$ in \eqref{eq:cutoff} now gives
\[
      \langle\omega_a^*(n)^s\rangle_X
        \sim \mathfrak I_s\mathfrak S_s(a,b)L^\beta\qquad(s>1).
\]

We finish by passing from dyadic intervals to the cumulative sum.
For $s\ne1$ put $\alpha=0$ if $s<1$ and $\alpha=\beta$ if $s>1$,
and write $C_s$ for the corresponding constant in \eqref{eq:main}.
What we have proved here and in \eqref{eq:less} is
\[
 \sum_{\substack{x<n\le2x\\ n+b\in\PP}}\omega_a^*(n)^s
         \sim C_s x(\log x)^{\alpha-1}.
\]
Set $N=X-b$ and sum this formula with $x=N/2^{h+1}$, $h\ge0$,
as long as $x\ge\sqrt N$. For each fixed $h$, after division by
$N(\log N)^{\alpha-1}$ the contribution tends to $C_s2^{-h-1}$.
Over the indicated range it is bounded by $O_s(2^{-h})$, since
$\log x\asymp\log N$. The remaining $n\le 2\sqrt N$ contribute
$O_s(\sqrt N(\log N)^{Q-1})$ by $\omega_a^*(n)\le\tau(n)$ and
the divisor moment estimate. Summing the convergent geometric
majorant and using $\pi(X)\sim X/\log X$ proves \eqref{eq:main}.
The first moment was dealt with in Section~\ref{sec:lower}.
\hfill$\square$

\section{The constants at integral orders}\label{sec:constants}

Let $s=k$ be an integer at least two. For a common partition $P$ take
the $k$ independent choices of a divisor given $P$ as in
Lemma~\ref{lem:law}. Applying conditional independence first with
a cutoff and then monotone convergence, we obtain
\[
 \Gamma(2^k)\mathfrak I_k
     =\EE\left[\prod_{i=1}^k Z_i^{-1}\right].
\]
The Dirichlet parameters of the $2^k$ coordinates in that lemma
are now all one. The constant density on the simplex is
$\Gamma(2^k)$. Eliminating $t_\varnothing$ cancels the factor
$\Gamma(2^k)$ and proves \eqref{eq:integerI}.

A second integral is useful for evaluating this constant. There are
$N=2^k-1$ nonempty sets $S$. On the positive orthant let
$f(t)=\prod_i(\sum_{S\ni i}t_S)^{-1}$, which is homogeneous of
degree $-k$. Scaling the simplex by $r$ gives
\[
       \int_{\sum t_S\le r} f(t)\,dt=r^{N-k}\mathfrak I_k .
\]
Write $\exp(-\sum t_S)=\int_{\sum t_S}^\infty e^{-r}\,dr$
and use Tonelli's theorem. We get
\[
 \int_{\mathbb R_+^N}e^{-\sum t_S}f(t)\,dt
          =\Gamma(N-k+1)\mathfrak I_k .
\]
On representing each reciprocal in $f$ by
$1/x=\int_0^\infty e^{-ux}\,du$, integration in the $t_S$
gives
\begin{equation}\label{eq:laplace}
 (2^k-k-1)!\,\mathfrak I_k
  =\int_{\mathbb R_+^k}
       \prod_{S\ne\varnothing}
           \left(1+\sum_{i\in S}u_i\right)^{-1}
                     \,du_1\cdots du_k .
\end{equation}
For $k=2$ integration in $y$ by partial fractions gives
\begin{align*}
 \mathfrak I_2
  &=\int_0^\infty\!\!\int_0^\infty
       \frac{dx\,dy}{(1+x)(1+y)(1+x+y)}
   =\int_0^\infty\frac{\log(1+x)}{x(1+x)}\,dx\\
  &=\int_0^1\frac{-\log t}{1-t}\,dt
   =\sum_{m=1}^\infty\frac1{m^2}=\frac{\pi^2}{6}.
\end{align*}
In the third integral we substituted $t=(1+x)^{-1}$, and the
series follows by integrating the nonnegative geometric expansion.

For the arithmetic factor take $s=2$ in \eqref{eq:singular}. When
$p\nmid ab$, put $\rho=(p-2)/(p-1)$. The expression in braces is
\[
  \rho^3+\frac{\rho^2}{p-1}+
               \frac{2\rho p}{(p-1)^2}+
               \frac{p(p+1)}{(p-1)^3}
  =1+\frac1{p-1}+\frac4{(p-1)^2}.
\]
Multiplication by $1-1/p$ gives $1+4/(p(p-1))$. If $p\mid a$
the braces equal one, whether or not $p\mid b$. If $p\mid b$
and $p\nmid a$ they equal $(p-2)^2/(p-1)^2$.
These are exactly the three factors in \eqref{eq:C2}.
For example, replacing $(a,b)=(1,1)$ by $(1,3)$ changes only the
factor at $3$, from $5/3$ to $1/6$. Thus the leading constant for the second
moment is divided by ten. In particular a single comparison
sum independent of $b$ cannot be asymptotic to both moments.

\section{The sum of reciprocal totients}\label{sec:lcm}

We prove Theorem~\ref{thm:lcm}. Throughout this section $k\ge2$
is an integer, $Q=2^k$, $\beta=Q-k-1>0$ and
$C_k=\mathfrak I_k\mathfrak S_k(a,b)$. Put
\[
              D(n)=\lim_{w\to\infty}D_{b,w}(n).
\]
The product converges for every $n$, since all primes outside the
divisors of $nb$ contribute factors $1-1/(p-1)^2$. In particular
$0\le D(n)\ll_b R_2(n)$.

\begin{lemma}\label{lem:outer}
For the limiting weight just defined we have
\[
       \sum_{n\le X}D(n)\omega_a^*(n)^k
             \sim C_k X(\log X)^\beta .
\]
\end{lemma}

\begin{proof}
We first compare $\vartheta(n+b)$ and $D(n)$ on the interval
$X<n\le2X$. Fix $\varepsilon>0$ less than one. For either weight
$W(n)=\vartheta(n+b)$ or $W(n)=D(n)$, the contribution of the
tuples with exactly $j<k$ distinct divisors in
$\sum_{X<n\le2X}W(n)Y(n;\varepsilon)^k$ is
\[
    \ll_{k,\varepsilon} X L^{2^j-1-j}\qquad (1\le j<k).
\]
Indeed there are boundedly many patterns of equality. For each
pattern apply Corollary~\ref{cor:full} with $j$ distinct divisors,
$\rho=0$, dividing out the $j$ logarithmic weights. In the second
case use $D(n)\ll_b R_2(n)$ and omit the outer prime condition.
Since the exponent $2^j-1-j$ increases strictly for integers $j\ge1$,
these contributions are $o(XL^\beta)$.

For the remaining tuples, replace the product of the $k$ prime
indicators by
\[
        L^{-k}H_\varepsilon(d_1,\ldots,d_k)
                   \prod_{i=1}^k\vartheta(d_i+a).
\]
Here the divisors are proper and larger than $X^\varepsilon$.
The relative error on the support is $O_{k,a,\varepsilon}
(X^{-\varepsilon}/L)$ by the estimate preceding \eqref{eq:recover}.
The same upper bound with $j=k$ makes the total error $o(XL^\beta)$.
The tuples with some $v_S<X^\delta$ cost
$O_{k,\varepsilon}(XL^\beta(\delta+1/L))$ by
Corollary~\ref{cor:full}, since now $z=1$.

On the interior use the first replacement in the proof of
Proposition~\ref{prop:transfer} with $s=j=k$ and $F=1$.
In detail, \eqref{eq:transfer-step} and the uniform upper bound
for its intermediate sums at the end of that proof give an error
$o(XL^{Q-1})$ for this replacement alone, by letting $R\to\infty$
after $X\to\infty$. The primality conditions on all $d_i+a$ are
left unchanged. Interval indicators suffice by the uniform step
approximation used in Section~\ref{sec:global}, whose cost after
division by $L^k$ is $O_{k,\varepsilon}(\eta XL^\beta)$.
This replaces the outer weight by $D_{b,w}(n)$ for $w=L^B$,
where we may take $B>2$.

Telescoping the remaining local factors, as in the proof of
Proposition~\ref{prop:global}, gives for $n\le2X$
\[
 |D_{b,w}(n)-D(n)|
      \ll_b R_2(n)\left(\frac1w+
                  \sum_{\substack{p\mid n\\p>w}}\frac1p\right)
      \ll_b R_2(n)\frac{1+L}{w}.
\]
Thus Corollary~\ref{cor:full} with $C=2$ makes the error from
this last change $o(XL^\beta)$. Letting $\eta,\delta$ tend to zero
after taking the upper limit in $X$ proves
\begin{equation}\label{eq:outercompare}
  \sum_{X<n\le2X}(\vartheta(n+b)-D(n))Y(n;\varepsilon)^k
        =o_\varepsilon(XL^\beta).
\end{equation}

We justify removing the cutoff also for $D(n)$. In the proof of
\eqref{eq:falling}, omit the test on $n+b$ and keep $R_2(n)$ in
Lemma~\ref{lem:box}. We lose $L^{-1}$ from that test and replace
$L/X$ by $1/X$. Taking $\rho=0$ gives
\[
       X^{-1}\sum_{X<n\le2X} D(n)(Y_U(n))_j
                         \ll U^{2^j-1-j}.
\]
Expansion into falling factorials gives the bound $O(U^\beta)$
for the $k$th power. The sum of $D(n)$ over the interval is $O(X)$
by the case $j=0$. Consequently the same geometric summation as
in Corollary~\ref{cor:tails} bounds the $k$-norm of the discarded
divisors, with measure $D(n)/X$, by $O(1+(\varepsilon L)^{\beta/k})$.
For measure $\vartheta(n+b)/X$ this was already proved there, since
$\log(n+b)=L+O_b(1)$.

Take $k$th roots of the two nonnegative sums compared in
\eqref{eq:outercompare}, normalized by $XL^\beta$. Their difference
tends to zero for fixed $\varepsilon$, since
$|u^{1/k}-v^{1/k}|\le |u-v|^{1/k}$ for $u,v\ge0$. The reverse
triangle inequality and the two bounds just obtained show that
after restoring all divisors the upper limit of the absolute
difference is $O(\varepsilon^{\beta/k})$. Let $\varepsilon$ tend
to zero. The dyadic asymptotic in Section~\ref{sec:finish} now
gives
\[
       \sum_{X<n\le2X}D(n)\omega_a^*(n)^k\sim C_k XL^\beta.
\]
Summing dyadically proves the lemma. The initial interval
$n\le2\sqrt X$ is harmless by $D(n)\ll_b R_2(n)$ and the estimate
for $\sum_{n\le2\sqrt X}\tau(n)^k R_2(n)$.
\end{proof}

\subsection*{Extraction of the least common multiple}

Let $h(q)$ be the number of ordered $k$-tuples of positive integers
$d_i$ with $d_i+a\in\PP$ for every $i$ and $[d_1,\ldots,d_k]=q$.
Grouping tuples by their least common multiple gives exactly
\[
                 \omega_a^*(n)^k=\sum_{q\mid n}h(q).
\]
For $\sigma>1$, we therefore have
\begin{equation}\label{eq:dirichlet-lcm}
 \frac1{\zeta(\sigma)}
     \sum_{n\ge1}\frac{D(n)\omega_a^*(n)^k}{n^\sigma}
 =\sum_{q\ge1}\frac{h(q)}{q^\sigma}
       \left(\frac1{\zeta(\sigma)}
                \sum_{m\ge1}\frac{D(qm)}{m^\sigma}\right).
\end{equation}
The sums converge by Lemma~\ref{lem:outer}, and the terms are
nonnegative.

We compute the factor in parentheses uniformly in $q$. With
probabilities $m^{-\sigma}/\zeta(\sigma)$ the valuations of $m$
are independent and $p\mid m$ has probability $p^{-\sigma}$.
This follows by factoring the absolutely convergent series for
$\zeta(\sigma)$. In computing the expectation of $D(qm)$ we may
first truncate its product, since the partial products are bounded
by $O_b(R_2(q)R_2(m))$ and the latter has finite expectation for
each $q$ and $\sigma>1$. At a prime $p\mid q$ the local factor
is $p\one_{p\nmid b}/(p-1)$. At $p\nmid q$ its mean is
\[
 \frac{\rho_b(p)(1-p^{-\sigma})+\one_{p\nmid b}p^{-\sigma}}{1-1/p}
 =
 \begin{cases}
   (1-p^{-\sigma})/(1-1/p),&p\mid b,\\[2pt]
   1+(p^{1-\sigma}-1)/(p-1)^2,&p\nmid b .
 \end{cases}
\]
Each tends to one as $\sigma\downarrow1$. Away from the finitely
many primes dividing $b$, the absolute differences from one are
dominated by $(p-1)^{-2}$. Thus the sum of the absolute differences
over all primes tends to zero. This proves convergence to one of
the product over $p\nmid q$ uniformly in $q$, by bounding the
absolute difference of the product from one by the exponential of
this sum minus one. The parenthesis in \eqref{eq:dirichlet-lcm}
consequently equals
\[
          \one_{(q,b)=1}\frac{q}{\varphi(q)}(1+o(1))
                      \qquad(\sigma\downarrow1)
\]
uniformly in $q$.

Put $t=\sigma-1$. By partial summation and Lemma~\ref{lem:outer},
\[
 \sum_{n\ge1}\frac{D(n)\omega_a^*(n)^k}{n^{1+t}}
       \sim C_k\Gamma(\beta+1)t^{-\beta-1}\qquad(t\downarrow0).
\]
Indeed the partial summation integral is $(1+t)$ times the integral
of the summatory function against $x^{-2-t}\,dx$ on $[1,\infty)$.
The substitution $v=t\log x$ gives the asserted value for its main
term. On a sufficiently large fixed tail the relative error is
arbitrarily small, while the integral on the remaining compact
interval is bounded. Since $\zeta(1+t)\sim1/t$, the uniform estimate
above and nonnegativity yield
\begin{equation}\label{eq:tauber}
     \sum_{\substack{q\ge1\\(q,b)=1}}
        \frac{h(q)}{\varphi(q)}q^{-t}
              \sim C_k\Gamma(\beta+1)t^{-\beta}.
\end{equation}

We give the short Tauberian argument to keep track of the constant.
For $T>0$ form a measure on $[0,1]$ by placing mass
\[
           T^{-\beta}\frac{h(q)}{\varphi(q)}q^{-1/T}
             \quad\text{at } q^{-1/T}
             \quad\text{for every }(q,b)=1 .
\]
By \eqref{eq:tauber} its $j$th moment tends to
$C_k\Gamma(\beta+1)/(j+1)^\beta$ for each integer $j\ge0$.
These are precisely the moments of the image under $v\mapsto e^{-v}$
of the measure
\[
                  C_k\beta v^{\beta-1}e^{-v}\,dv,\qquad v>0.
\]
The total masses are bounded, so polynomial approximation gives
weak convergence. The bounded function equal to $1/x$ for
$e^{-1}\le x\le1$ and zero otherwise has only one discontinuity,
of limiting mass zero. Integration against this function gives
\[
       T^{-\beta}\sum_{\substack{q\le e^T\\(q,b)=1}}
              \frac{h(q)}{\varphi(q)}
            \longrightarrow C_k\beta\int_0^1 v^{\beta-1}\,dv=C_k .
\]
This is \eqref{eq:lcm} on taking $T=\log X$.

Finally, the unrestricted sum is the same sum with $b=1$.
At a prime $p\mid b$ dividing $a$, the braces in
\eqref{eq:singular} equal one for both shifts $b$ and $1$.
At a prime $p\mid b$ not dividing $a$, the braces for $b$ are
$\rho_a(p)^k$, while for $1$ the difference from this value is
\[
 \sum_{e\ge1}\frac{(\rho_a(p)+e)^k-\rho_a(p)^k}{p^e}>0 .
\]
Every other factor agrees. Positivity of the products now proves
the last assertion of Theorem~\ref{thm:lcm}.
\hfill$\square$

\end{document}